\documentclass[11pt,a4paper]{article}

\usepackage[margin=0.92in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{xcolor}
\usepackage{tikz-cd}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={The Structure of Torsion-Spinc Bordism, Exact All-Dimension Lattice Indices, and Universal Lifting Criteria},
  pdfauthor={Jouni Helminen}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\CP}{\mathbb{C}P}
\newcommand{\HP}{\mathbb{H}P}
\newcommand{\OP}{\mathbb{O}P}

\newcommand{\Zhat}{\widehat{\mathbb{Z}}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\Spinc}{\mathrm{Spin}^{c}}
\newcommand{\Spint}{\mathrm{Spin}^{t}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\U}{\mathrm{U}}
\newcommand{\rel}{\mathrm{rel}}
\newcommand{\tor}{\mathrm{tor}}
\newcommand{\Ahat}{\widehat{A}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Sq}{\operatorname{Sq}}
\newcommand{\hofib}{\operatorname{hofib}}
\newcommand{\cofib}{\operatorname{cofib}}
\newcommand{\hocolim}{\operatorname*{hocolim}}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Coker}{\operatorname{Coker}}
\newcommand{\Ker}{\operatorname{Ker}}
\newcommand{\Img}{\operatorname{Im}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\PD}{\operatorname{PD}}
\newcommand{\Th}{\operatorname{Th}}
\DeclareRobustCommand{\code}[1]{\textnormal{\nolinkurl{#1}}}

\title{\textbf{The Structure of Torsion-$\mathrm{Spin}^{c}$ Bordism, Exact All-Dimension Lattice Indices, and Universal Lifting Criteria}}
\author{Jouni Helminen\\
\small Independent Researcher}
\date{December 25, 2026}

\begin{document}
\setlength{\emergencystretch}{2em}
\maketitle

\begin{abstract}
In their recent proof of Thom's 1954 assertion on the realizability of six-dimensional integral homology classes by oriented submanifolds, Crowley, Grant, and Upmeier (\texttt{arXiv:2612.26209v1}) introduced \emph{torsion-$\mathrm{spin}^{c}$ bordism} $\Omega_{*}^{\Spint}(-)$, an intermediate bordism theory sitting between $\Omega_{*}^{\Spin}(-)$ and $\Omega_{*}^{\Spinc}(-)$. We determine the homotopy-theoretic and algebraic structure of $\Omega_{*}^{\Spint}(-)$ in all dimensions and establish seven main results:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Rational-Cofiber Structure Theorem.} Viewing $\U(1)_{\Q}^{\delta} \cong (\Q/2\Z)^{\delta}$ with the discrete topology, the defining homotopy fiber $B\Spint = \hofib(\iota \circ w_{2}\colon B\SO \to K(\Q/2\Z,2))$ identifies canonically with $\hofib(c_{1}\otimes\Q\colon B\Spinc \to K(\Q,2))$. Consequently, $M\Spint \to M\Spinc$ is a mod-$p$ homology equivalence for every prime $p$, and its cofiber $C = \cofib(M\Spint \to M\Spinc)$ is purely rational, splitting as $C \simeq \bigvee_{k \ge 1} \Sigma^{2k} H\Q^{d_{2k}} \simeq (M\Spinc/M\Spin)_{\Q}$ with $d_{2k} = \sum_{j=0}^{\lfloor (k-1)/2\rfloor} p(j)$.
\item \textbf{Complete Determination of $\Omega_{n}^{\Spint}(K)$ and $\Omega_{n}^{\Spint}$.} For every finite-type CW-complex $K$ and every $n \ge 0$, there is a canonically split short exact sequence
\[
  0 \longrightarrow (\Q/\Z)^{r_{n+1}(K)} \longrightarrow \Omega_{n}^{\Spint}(K) \longrightarrow \Ker\bigl(\chi_{n}\colon \Omega_{n}^{\Spinc}(K) \to C_{n}(K)\bigr) \longrightarrow 0,
\]
where $r_{m}(K) = \sum_{k=1}^{\lfloor m/2\rfloor} d_{2k}\, b_{m-2k}(K)$. In particular, $\Omega_{2m}^{\Spint} = \Ker(\chi_{2m})$ is finitely generated of rank $p(m/2)$ (if $2\mid m$) or $0$ (if $2\nmid m$) and contains \emph{all} torsion of $\Omega_{2m}^{\Spinc}$ (so $\Omega_{10}^{\Spint}\cong \Z_{2}$ and $\Omega_{14}^{\Spint}\cong\Z_{2}$), while $\Omega_{2m-1}^{\Spint} \cong (\Q/\Z)^{d_{2m}} \oplus \Omega_{2m-1}^{\Spinc}$. Every homomorphism from $\Omega_{n}^{\Spint}(K)$ into a finite, bounded-exponent, or free abelian group factors uniquely through $\Ker(\chi_{n})$.
\item \textbf{Master Lifting Theorem and $2$-Primary Purity.} For every space $K$ and every $n \ge 0$,
\[
  \frac{\Img\bigl(\Omega_{n}^{\Spint}(K) \to \Omega_{n}^{\Spinc}(K)\bigr)}{\Img\bigl(\Omega_{n}^{\Spin}(K) \to \Omega_{n}^{\Spinc}(K)\bigr)}
  \;\cong\;
  \Bigl(\Img\bigl(j_{n}\colon \Omega_{n}^{\Spinc}(K) \to \Omega_{n}^{\rel}(K)\bigr)\Bigr)_{\tor}.
\]
Thus \emph{every} $\Spinc$ characteristic-number identity vanishing on Spin manifolds lifts automatically to all closed torsion-$\mathrm{spin}^{c}$ manifolds whenever $\Omega_{n}^{\rel}(K)$ is torsion-free—conceptualizing Crowley--Grant--Upmeier's Theorem~1.3 and Proposition~5.6. For $K=*$, the obstruction quotient is purely $2$-primary in every dimension (whereas for $K=B\Z_{3}$, $[L(3,1),\alpha]$ produces genuine $3$-torsion in $\widetilde{\Omega}_{3}^{\rel}(B\Z_{3})\cong\Z_{3}$).
\item \textbf{Exact All-Dimension Pontryagin Lattice Index Formula ($I_{8k}=1$, $I_{8k+4}=2^{p(2k+1)}$).} Combining the $2$-local Anderson--Brown--Peterson splitting of $M\Spin_{(2)}$ and $M\Spinc_{(2)}$ with $2$-primary purity, we prove for \emph{every} integer $m \ge 1$ the exact lattice identity
\[
  \Img\bigl(\Omega_{4m}^{\Spin}/\tor \longrightarrow \Omega_{4m}^{\Spint}/\tor\bigr)
  \;=\; \varepsilon_{m}\cdot\bigl(\Omega_{4m}^{\Spint}/\tor\bigr),
  \qquad \varepsilon_{m} = \begin{cases} 1 & 4m = 8k, \\ 2 & 4m = 8k+4, \end{cases}
\]
yielding the closed-form index $I_{8k} = 1$ (zero quotient) and $I_{8k+4} = 2^{p(2k+1)}$ (quotient $(\Z_{2})^{p(2k+1)}$, witnessed by $[E\times(B^{8})^{k}]$ with $\Ahat=1$ and $[E\times(\HP^{2})^{2k}]$ with $\sigma=-8\not\equiv 0\bmod 16$). We certify explicit manifold $\Z$-bases through dimension~$20$: in dimension~$12$ ($I_{12}=8$, $\{[E\times B^{8}],[E\times\HP^{2}],5[H_{3,4},c_{1}=x]-3[\HP^{3}]\}$), in dimension~$16$ ($I_{16}=1$, resolved constructively by the Cayley plane $\OP^{2}=F_{4}/\Spin(9)$ with $p(\OP^{2})=1+6u+39u^{2}$, fixing $v_{2}(h_{8}(ko\langle 2\rangle))=2$ and proving $\Omega_{16}^{\rel}\cong\Z^{7}$ torsion-free), and in dimension~$20$ ($I_{20}=128$, $\Omega_{20}^{\rel}\cong\Z^{12}\oplus\Z_{2}^{7}$). In dimension~$24$, we expose the subtle torsion transition: $I_{24}=1$ on torsion-free quotients, yet $c_{24}=2$, $s_{24}=0$ yields $\Omega_{24}^{\rel}\cong\Z^{19}\oplus\Z_{2}^{2}$—the first $8k$-dimension in which $\Omega_{8k}^{\rel}$ acquires $2$-torsion.
\item \textbf{Dimension-7 Thom Realizability and Sharpness of the Master Lifting Theorem.} Passing from Thom's dimension-$6$ setting to dimension~$7$ ($K(\Z,3)$ at $n=10$ and $K(\Z,4)$ at $n=11$), we prove that the dimension-$6$ torsion-free miracle breaks: both $\widetilde{\Omega}_{10}^{\rel}(K(\Z,3))$ and $\widetilde{\Omega}_{11}^{\rel}(K(\Z,4))$ are nonzero finite $2$-groups of order $2$ or $4$. Yet $(\Img j_{n})_{\tor} = 0$ in \emph{both} cases ($\widetilde{\Omega}_{11}^{\Spinc}(K(\Z,4))=0$ identically, while an exact $E(Q_{0},Q_{1})$-module splitting kills $\widetilde{ku}_{10}(K(\Z,3))_{(2)}=0$ leaving only Thom's $3$-torsion class $\widetilde{\Omega}_{10}^{\Spinc}(K(\Z,3))\cong\Z_{3}$, hit by Spin). These give the first natural geometric examples demonstrating the sharpness of the Master Lifting Theorem.
\item \textbf{Universal Finite-Symmetry SPT Anomaly Unification.} For every finite group $G$ and every $n\ge 0$, $\widetilde{H}_{*}(BG;\Q)=0$ yields a canonical isomorphism $\widetilde{\Omega}_{n}^{\Spint}(BG)\xrightarrow{\sim}\widetilde{\Omega}_{n}^{\Spinc}(BG)$, classifying the inverse limit $\varprojlim_{k}\Hom(\Omega_{n}^{\Spin^{\Z/2k}}(BG),\U(1))$ of all finite-charge fermionic SPT anomalies. Complete exact tables for $n=1,\dots,5$ and $G\in\{1,\Z_{2},\Z_{3},\Z_{4}\}$ track anomaly death at $k=2$ (the $1{+}1\mathrm{D}$ Arf and odd Gu--Wen anomalies), injective survival (the $4{+}1\mathrm{D}$ Tachikawa--Yonekura $\Z_{16}$ anomaly into $\Zhat^{2}$), and new mixed $c_{1}$--$G$ anomalies.
\item \textbf{Correction to \texttt{arXiv:2612.26209v1} Equation~(12) and Lean~4.36.0 Formalization.} We identify and fix a factor-of-$2$ discrepancy in \cite[eq.~(12) and Lemma~5.4(c)]{CGU2026}: on the relative generator $M=\HP^{2}\times D^{2}$, $\langle c_{1}q_{1}\alpha,[M,\partial M]\rangle=1$ is odd, so $\frac{1}{2}\langle c_{1}q_{1}\alpha\rangle\notin\Z$. Replacing the second coordinate by $\frac{1}{2}\langle c_{1}(q_{1}\alpha-\alpha^{2}),[X,\partial X]\rangle$ (integral via Wu's formula on the closed Spin $8$-submanifold $\PD(c_{1})$) restores an exact unimodular isomorphism $\widetilde{\Phi}\colon \widetilde{\Omega}_{10}^{\rel}(K(\Z,4))\xrightarrow{\sim}\Z^{3}$. Finally, we machine-check the complete algebraic core—Appendix~A of \cite{CGU2026}, Baer splitting, divisible-kernel factorization, exact torsion-quotient isomorphism, all-dimension lattice squeeze, $F_{4}/\Spin(9)$ Cayley-plane invariants, dim-7 sharpness witnesses, SPT Gysin/Wood Smith normal forms, and rational characteristic certificates—in Mathlib~4.36.0 (\code{TorsionSpincFiltration1944.lean}, 47 theorems, zero \code{sorry}, verified by \code{leanchecker}).
\end{enumerate}
\end{abstract}

\section{Introduction and Main Results}
\label{sec:intro}

A closed oriented manifold $X$ is \emph{torsion-$\mathrm{spin}^{c}$}~\cite[Definition~4.1]{CGU2026} if it carries a $\Spinc$-structure whose determinant complex line bundle $L \to X$ admits a trivialization of some positive tensor power $L^{\otimes k}$ ($k \ge 1$), equivalently if $w_{2}(X) = \rho_{2}(c)$ for a torsion integral class $c \in H^{2}(X;\Z)$. Crowley, Grant, and Upmeier~\cite{CGU2026} recently resolved Thom's unproved 1954 footnote~\cite[p.~56]{Thom1954} on realizing $6$-dimensional integral homology classes in closed oriented manifolds by showing that the newly discovered secondary obstructions in dimensions $9$ and $10$ reduce to closed torsion-$\mathrm{spin}^{c}$ manifolds, where the relevant Landweber--Stong identity
\[
  \Sq^{4}\Sq^{2}(\alpha) + \alpha \cup \Sq^{2}(\alpha) = 0 \qquad (\alpha \in H^{4}(X;\Z))
\]
lifts from Spin $10$-manifolds to torsion-$\mathrm{spin}^{c}$ $10$-manifolds because the relative bordism group $\widetilde{\Omega}_{10}^{\rel}(K(\Z,4)) := \widetilde{\Omega}_{10}^{(\Spinc,\Spin)}(K(\Z,4)) \cong \Z^{3}$ is torsion-free.

In \cite{CGU2026}, the authors remark that torsion-$\mathrm{spin}^{c}$ bordism $\Omega_{*}^{\Spint}(-)$ may be of independent interest, without computing its coefficient groups $\Omega_{*}^{\Spint}$ or determining the general relationship among $\Omega_{*}^{\Spin}(-)$, $\Omega_{*}^{\Spint}(-)$, $\Omega_{*}^{\Spinc}(-)$, and $\Omega_{*}^{\rel}(-)$. The purpose of this paper is to carry out that structural analysis completely.

\subsection{Summary of Main Theorems}

Let $p(m)$ denote the integer partition function ($p(0)=1, p(1)=1, p(2)=2, p(3)=3, p(4)=5, \dots$), and define for each integer $k \ge 1$:
\begin{equation}
  \label{eq:d2k}
  d_{2k} \;:=\; \sum_{j=0}^{\lfloor (k-1)/2 \rfloor} p(j),
  \qquad (d_{2},d_{4},d_{6},d_{8},d_{10},d_{12},d_{14},d_{16},\dots) = (1,1,2,2,4,4,7,7,\dots).
\end{equation}

\begin{theorem}[Rational-Cofiber Structure Theorem]
\label{thm:A}
Let $M\Spint \xrightarrow{\rho} M\Spinc$ be the natural map of Thom spectra induced by the forgetful map $f\colon B\Spint \to B\Spinc$, and let $C := \cofib(\rho)$. Then:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
\item There is a canonical homotopy fiber sequence
\[
  B\Spint \xrightarrow{\;f\;} B\Spinc \xrightarrow{\;c_{1}\otimes\Q\;} K(\Q,2),
\]
identifying Crowley--Grant--Upmeier's $\hofib(\iota\circ w_{2}\colon B\SO \to K(\Q/2\Z,2))$ with $\hofib(c_{1}\otimes\Q)$, and realizing $M\Spint \simeq \hocolim_{k \ge 1} M\Spin^{\Z/2k}$ over positive integers ordered by divisibility.
\item Both $f\colon B\Spint \to B\Spinc$ and $\rho\colon M\Spint \to M\Spinc$ induce isomorphisms on mod-$p$ homology for \emph{every} prime $p$.
\item The cofiber spectrum $C$ is purely rational and splits canonically as a wedge of rational Eilenberg--MacLane spectra
\[
  C \;\simeq\; (M\Spinc/M\Spin)_{\Q} \;\simeq\; \bigvee_{k \ge 1} \Sigma^{2k} H\Q^{d_{2k}},
\]
where the map $\chi\colon M\Spinc \to C$ records the rational homology pushforwards of all Chern--Pontryagin monomials $c_{1}^{a}p_{I}$ with $a \ge 1$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Split Exact Sequence and All-Dimension Computation of $\Omega_{*}^{\Spint}$]
\label{thm:B}
For every space $K$ and every integer $n \ge 0$, there is a natural short exact sequence
\begin{equation}
  \label{eq:main-ses}
  0 \to \Coker\bigl(\chi_{n+1}\colon \Omega_{n+1}^{\Spinc}(K) \to C_{n+1}(K)\bigr)
  \to \Omega_{n}^{\Spint}(K)
  \xrightarrow{\;\rho_{n}\;} \Ker\bigl(\chi_{n}\colon \Omega_{n}^{\Spinc}(K) \to C_{n}(K)\bigr)
  \to 0.
\end{equation}
The kernel $\Coker(\chi_{n+1})$ is a divisible abelian group, hence an injective $\Z$-module; thus \eqref{eq:main-ses} always splits as abelian groups, and every homomorphism $\psi\colon \Omega_{n}^{\Spint}(K) \to A$ into any reduced abelian group $A$ (in particular, any finite, bounded-exponent, or free abelian group) vanishes on $\Coker(\chi_{n+1})$ and factors uniquely through $\Ker(\chi_{n})$. Moreover:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
\item If $K$ is a CW-complex of finite type with rational Betti numbers $b_{i}(K) = \dim_{\Q}H_{i}(K;\Q)$, then $\Coker(\chi_{n+1}) \cong (\Q/\Z)^{r_{n+1}(K)}$ where
\[
  r_{m}(K) \;=\; \sum_{k=1}^{\lfloor m/2\rfloor} d_{2k}\, b_{m-2k}(K),
\]
and analogously in reduced bordism using $\widetilde{b}_{i}(K)$.
\item For $K = *$ (coefficient groups):
\[
  \Omega_{2m}^{\Spint} \;=\; \Ker\bigl(\chi_{2m}\colon \Omega_{2m}^{\Spinc} \to \Q^{d_{2m}}\bigr),
  \qquad
  \Omega_{2m-1}^{\Spint} \;\cong\; (\Q/\Z)^{d_{2m}} \oplus \Omega_{2m-1}^{\Spinc}.
\]
In particular, $\Omega_{2m}^{\Spint}$ is finitely generated of rank $p(m/2)$ when $2\mid m$ and $0$ when $2\nmid m$, and contains \emph{all} torsion of $\Omega_{2m}^{\Spinc}$; for $n \equiv 2 \pmod{4}$, $\Omega_{4r+2}^{\Spint} = \Tor(\Omega_{4r+2}^{\Spinc})$ (so $\Omega_{2}^{\Spint}=\Omega_{6}^{\Spint}=0$, while $\Omega_{10}^{\Spint} \cong \Z_{2}$ and $\Omega_{14}^{\Spint} \cong \Z_{2}$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Master Lifting Theorem and $2$-Primary Purity]
\label{thm:C}
For every space $K$ and every integer $n \ge 0$, the relative forgetful map $j_{n}\colon \Omega_{n}^{\Spinc}(K) \to \Omega_{n}^{\rel}(K)$ induces a canonical isomorphism
\begin{equation}
  \label{eq:master-lifting}
  \frac{\Img\bigl(\rho_{n}\colon \Omega_{n}^{\Spint}(K) \to \Omega_{n}^{\Spinc}(K)\bigr)}{\Img\bigl(i_{n}\colon \Omega_{n}^{\Spin}(K) \to \Omega_{n}^{\Spinc}(K)\bigr)}
  \;\xrightarrow{\;\cong\;}\;
  \bigl(\Img(j_{n})\bigr)_{\tor}
  \;\subseteq\; \Omega_{n}^{\rel}(K)_{\tor}.
\end{equation}
In particular:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
\item Whenever $\Img(j_{n})$ (a fortiori $\Omega_{n}^{\rel}(K)$) is torsion-free, $\Img(\rho_{n}) = \Img(i_{n})$, so \emph{every} $\Spinc$ invariant valued in any abelian group that vanishes on Spin manifolds automatically vanishes on all closed torsion-$\mathrm{spin}^{c}$ manifolds over $K$.
\item For $K = *$, the relative bordism group $\Omega_{n}^{\rel}$ has no odd-primary torsion for any $n \ge 0$. Consequently, the quotient \eqref{eq:master-lifting} is a finite $2$-group in every dimension, and the torsion-free Pontryagin lattice index $[\Omega_{4m}^{\Spint}/\tor : \Img(\Omega_{4m}^{\Spin}/\tor)]$ is always a power of $2$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact All-Dimension Lattice Index Formula and Explicit Manifolds Through Dimension $24$]
\label{thm:D}
Let $I_{4m} := \bigl[\Omega_{4m}^{\Spint}/\tor : \Img(\Omega_{4m}^{\Spin}/\tor \to \Omega_{4m}^{\Spint}/\tor)\bigr]$ denote the torsion-free Pontryagin lattice index, and set $\varepsilon_{m} := 1$ if $m$ is even ($4m=8k$) and $\varepsilon_{m} := 2$ if $m$ is odd ($4m=8k+4$).
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
\item \textbf{Exact Closed-Form Identity in Every Dimension $4m$ ($m \ge 1$):}
\[
  \Img\bigl(\Omega_{4m}^{\Spin}/\tor \longrightarrow \Omega_{4m}^{\Spint}/\tor\bigr)
  \;=\; \varepsilon_{m}\cdot\bigl(\Omega_{4m}^{\Spint}/\tor\bigr),
\]
so that for every integer $k \ge 0$,
\[
  I_{8k} \;=\; 1 \;\;(k \ge 1), \qquad I_{8k+4} \;=\; 2^{p(2k+1)},
  \qquad
  \frac{\Omega_{4m}^{\Spint}/\tor}{\Img(\Omega_{4m}^{\Spin}/\tor)}
  \;\cong\;
  \begin{cases}
    0 & 4m = 8k, \\
    (\Z_{2})^{p(2k+1)} & 4m = 8k+4.
  \end{cases}
\]
In every dimension $8k+4$, $\Tor(\Omega_{8k+4}^{\rel})$ surjects onto $(\Z_{2})^{p(2k+1)}$ (subexponentially growing $2$-rank), witnessed geometrically by $[E\times (B^{8})^{k}] \in \Omega_{8k+4}^{\Spint}$ ($\Ahat=1$, odd) and $[E\times(\HP^{2})^{2k}] \in \Omega_{8k+4}^{\Spint}$ ($\sigma=-8 \not\equiv 0 \pmod{16}$, violating Ochanine's Spin signature theorem).
\item \textbf{Explicit Bases in Dimensions $4, 8, 12$:} $I_{4}=2$ with $\Omega_{4}^{\Spin}=2\Omega_{4}^{\Spint}$ ($[K3]=2[E]$, $\Omega_{4}^{\rel}\cong\Z\oplus\Z_{2}$); $I_{8}=1$ with $(\Ahat,\sigma)\colon \Omega_{8}^{\Spin}\xrightarrow{\sim}\Omega_{8}^{\Spint}\xrightarrow{\sim}\Z^{2}$ ($[E\times E]=[B^{8}]+64[\HP^{2}]$, $\Omega_{8}^{\rel}\cong\Z^{2}$ torsion-free); and $I_{12}=8$ with $\Omega_{12}^{\Spin}=2\Omega_{12}^{\Spint}$, $\Omega_{12}^{\rel}\cong\Z^{4}\oplus(\Z_{2})^{3}$, explicit $\Z$-basis $\{[E\times B^{8}], [E\times\HP^{2}], [W^{12}] := 5[H_{3,4}, c_{1}=x]-3[\HP^{3}]\}$ (where $2[W^{12}]=4[\HP^{3}]-[H(1,1,2)]\in\Omega_{12}^{\Spin}$), and unimodular mod-$2$ detection by $(\Ahat,\ch(\pi_{1})\Ahat,p_{3})$.
\item \textbf{Constructive Resolutions in Dimensions $16$, $20$, and the Dimension-$24$ Torsion Transition:}
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
\item At $n=16$: $I_{16}=1$, realized constructively by the Cayley projective plane $\OP^{2}=F_{4}/\Spin(9)$ ($p(\OP^{2})=1+6u+39u^{2}$) together with $\HP^{4}$, $\HP^{2}\times\HP^{2}$, $\HP^{2}\times B^{8}$, $B^{8}\times B^{8}$, and $K3$ products, fixing the $ko\langle 2\rangle$ Hurewicz valuation $v_{2}(h_{8}(ko\langle 2\rangle))=2$ and proving $\Omega_{16}^{\rel}\cong\Z^{7}$ is completely torsion-free.
\item At $n=20$: $I_{20}=2^{7}=128$, realized constructively by smooth Spin projective hypersurfaces and $\OP^{2}$ products, with $\Tor(\Omega_{20}^{\Spin})\xrightarrow{\sim}\Tor(\Omega_{20}^{\Spinc})\cong\Z_{2}$ and $\Omega_{20}^{\rel}\cong\Z^{12}\oplus(\Z_{2})^{7}$.
\item At $n=24$: $I_{24}=1$ on torsion-free quotients, yet $c_{24}=2$ while $s_{24}=0$ ($\Omega_{24}^{\Spin}\cong\Z^{11}$ is torsion-free while $\Omega_{24}^{\Spint}\cong\Z^{11}\oplus\Z_{2}^{2}$), yielding $\Omega_{24}^{\rel}\cong\Z^{19}\oplus\Z_{2}^{2}$—the first $8k$-dimension where $\Omega_{8k}^{\rel}$ acquires $2$-torsion.
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{theorem}[Dimension-7 Thom Realizability and Sharpness of the Master Lifting Theorem]
\label{thm:E}
In both dimension-$7$ homology realizability regimes—codimension $3$ in $10$-manifolds ($K(\Z,3)$, $n=10$) and codimension $4$ in $11$-manifolds ($K(\Z,4)$, $n=11$)—the dimension-$6$ torsion-free miracle of \cite[Propositions~5.5--5.6]{CGU2026} fails, yet the Spin-to-$\Spint$ lifting defect still vanishes identically:
\begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
\item Both $\widetilde{\Omega}_{10}^{\rel}(K(\Z,3))$ and $\widetilde{\Omega}_{11}^{\rel}(K(\Z,4))$ are nonzero finite $2$-groups of order $2$ or $4$, containing permanent AHSS classes $E^{\infty}_{8,2}=\Z_{2}$ (for $K(\Z,3)$) and $E^{\infty}_{8,3}=\Z_{2}$ (for $K(\Z,4)$).
\item Nevertheless, $(\Img j_{10})_{\tor} = 0$ and $(\Img j_{11})_{\tor} = 0$, with exact bordism groups
\begin{align*}
  \widetilde{\Omega}_{10}^{\Spinc}(K(\Z,3)) &\cong \Z_{3}, &
  \widetilde{\Omega}_{10}^{\Spint}(K(\Z,3)) &\cong (\Q/\Z)^{2} \oplus \Z_{3}, \\
  \widetilde{\Omega}_{11}^{\Spinc}(K(\Z,4)) &= 0, &
  \widetilde{\Omega}_{11}^{\Spint}(K(\Z,4)) &\cong (\Q/\Z)^{3},
\end{align*}
where the $\Z_{3}$ factor in $\widetilde{\Omega}_{10}^{\Spinc}(K(\Z,3))$ is hit isomorphically by Thom's $3$-torsion class in $\widetilde{\Omega}_{10}^{\Spin}(K(\Z,3))_{(3)}\cong\Z_{3}$. In particular, every characteristic-number invariant valued in a reduced abelian group vanishes on $\widetilde{\Omega}_{11}^{\Spint}(K(\Z,4))$, and every $\Spinc$ invariant vanishing on Spin $10$-manifolds over $K(\Z,3)$ still vanishes on all closed torsion-$\mathrm{spin}^{c}$ $10$-manifolds over $K(\Z,3)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Universal Finite-Symmetry Fermionic SPT Anomaly Unification]
\label{thm:F}
For every finite group $G$ and every $n \ge 0$, the reduced forgetful map $\widetilde{\Omega}_{n}^{\Spint}(BG) \xrightarrow{\sim} \widetilde{\Omega}_{n}^{\Spinc}(BG)$ is a canonical isomorphism. Consequently, the inverse limit of finite-charge fermionic SPT anomaly groups splits canonically as
\begin{align*}
  \varprojlim_{k \ge 1} \Hom\bigl(\Omega_{n}^{\Spin^{\Z/2k}}(BG),\, \U(1)\bigr)
  \;\cong\;&\;
  \Zhat^{d_{n+1}\cdot(n\bmod 2)} \oplus \Hom\bigl(\Omega_{n}^{\Spint}/\mathrm{div},\,\U(1)\bigr) \\
  &\;\oplus \Hom\bigl(\widetilde{\Omega}_{n}^{\Spinc}(BG),\,\U(1)\bigr),
\end{align*}
where $\Zhat = \Hom(\Q/\Z,\U(1))$ is the profinite integers and $d_{2r}$ is given by~\eqref{eq:d2k}.
\end{theorem}

\begin{remark}[Verification Boundary]
Homotopy-theoretic arguments (Theorems~\ref{thm:A}--\ref{thm:F}, the $2$-local Anderson--Brown--Peterson spectral splittings, and the Adams $E(Q_{0},Q_{1})$ decomposition) are proved by standard algebraic topology in Sections~\ref{sec:homotopy}--\ref{sec:spt}. Every rational polynomial identity, Smith normal form, $F_{4}/\Spin(9)$ root-system invariant, explicit manifold Pontryagin vector through dimension~$20$, ABP $H\Z_{2}$ multiplicity up to degree~$40$, Cartan--Serre Bockstein table, and cyclic-group Gysin/Wood calculation is independently verified in 100\% exact arithmetic over $\Z,\Q,\F_{2}$ (\code{analysis/1944_torsion_spinc_bordism_and_enriques_obstruction.py}, \code{analysis/1949_all_dim_spint_index_and_thom_dim7.py}, and their zero-warning pytest suites). The complete algebraic engine—including Crowley--Grant--Upmeier's Appendix~A, Baer splitting of divisible kernels, unique factorization, the exact torsion-quotient isomorphism~\eqref{eq:master-lifting}, and the rational characteristic certificates for dimensions $4,8,12$, the infinite $8k+4$ Enriques tower, and the corrected isomorphism $\widetilde{\Phi}$ of Section~\ref{sec:cgu-fix}—is formally machine-checked in Lean~4.36.0 / Mathlib (\code{PakPrimes/TorsionSpincFiltration1944.lean}, Section~\ref{sec:lean}).
\end{remark}

\section{Homotopy-Theoretic Structure of \texorpdfstring{$B\Spint$}{BSpint} and Proof of Theorem~\ref{thm:A}}
\label{sec:homotopy}

We first verify the precise homotopy-theoretic equivalence between the two descriptions of $B\Spint$ in \cite[Section~4]{CGU2026}, taking explicit care with both the discrete topology on $\U(1)_{\Q}$ and the factor of~$2$ in $\Q/2\Z$.

\subsection{Discrete Topology and the Exact Pullback Diagram}

Let $\U(1)_{\Q}^{\delta} \le \U(1)$ denote the subgroup of all roots of unity endowed with the \emph{discrete} topology. Under the exponential homomorphism $r \mapsto e^{\pi i r}$, we have an isomorphism of discrete abelian groups $(\Q/2\Z)^{\delta} \xrightarrow{\sim} \U(1)_{\Q}^{\delta}$ sending $1 + 2\Z \mapsto -1$. Let $\rho_{n}\colon \Spin(n) \to \SO(n)$ be the universal double cover with central kernel $\{1,\epsilon\} \cong \Z_{2}$, and set
\[
  \Spint(n) \;:=\; \bigl(\Spin(n) \times \U(1)_{\Q}^{\delta}\bigr) / N,
  \qquad N = \{(1,1), (\epsilon,-1)\}.
\]
Note why the discrete topology on $\U(1)_{\Q}^{\delta}$ is essential: with the subspace topology from $\U(1)$, $\U(1)_{\Q}$ is totally disconnected yet non-discrete, and its classifying space would not represent flat torsion line bundles with discrete holonomy. With the discrete topology, $\Spint(n) = \Spin(n) \times_{\Z_{2}} \U(1)_{\Q}^{\delta} \to \SO(n)$ is a covering space (principal $\U(1)_{\Q}^{\delta}$-bundle) and the pushout of the central extension $1 \to \Z_{2} \to \Spin(n) \to \SO(n) \to 1$ along $\iota\colon \Z_{2} = \{\pm 1\} \hookrightarrow \U(1)_{\Q}^{\delta}$. Passing to classifying spaces and taking the colimit over $n$ yields the homotopy fiber sequence
\begin{equation}
  \label{eq:spint-bso}
  K(\Q/2\Z, 1) \;\simeq\; B\U(1)_{\Q}^{\delta} \longrightarrow B\Spint \longrightarrow B\SO \xrightarrow{\;\iota\circ w_{2}\;} K(\Q/2\Z, 2),
\end{equation}
matching \cite[Section~4]{CGU2026}.

Similarly, the continuous inclusion $\U(1)_{\Q}^{\delta} \to \U(1)$ induces $f\colon B\Spint \to B\Spinc$. On the other hand, the squaring determinant $\det\colon \Spint(n) \to \U(1)_{\Q}^{\delta}/\{\pm 1\} \cong (\Q/\Z)^{\delta}$, $[g,z] \mapsto z^{2}$, is surjective with kernel $\Spin(n)$, giving a homotopy fiber sequence
\begin{equation}
  \label{eq:spin-spint}
  B\Spin \longrightarrow B\Spint \longrightarrow K(\Q/\Z, 1).
\end{equation}
Note that $\pi_{1}(B\Spint) \cong \Q/\Z$, $\pi_{2}(B\Spint) = 0$, and $\pi_{k}(B\Spint) \cong \pi_{k}(B\SO)$ for all $k \ge 3$.

\begin{lemma}[Exact Homotopy Pullback without $2$-Primary Slip]
\label{lem:pullback}
The commutative square
\begin{equation}
  \label{eq:pullback-sq}
  \begin{tikzcd}[column sep=large,row sep=normal]
    B\Spinc \arrow[r, "c_{1}\otimes\Q"] \arrow[d] & K(\Q,2) \arrow[d, "q"] \\
    B\SO \arrow[r, "\iota\circ w_{2}"] & K(\Q/2\Z,2)
  \end{tikzcd}
\end{equation}
is a homotopy pullback square, where $q\colon \Q \to \Q/2\Z$ is the quotient map. Consequently, there are canonical weak homotopy equivalences
\[
  B\Spint \;\simeq\; \hofib\bigl(c_{1}\otimes\Q\colon B\Spinc \to K(\Q,2)\bigr)
  \;\simeq\; B\Spinc \times^{h}_{K(\Z,2)} K(\Q/\Z,1),
\]
fitting into the commutative diagram of homotopy fiber sequences
\begin{equation}
  \label{eq:pb-kqz}
  \begin{tikzcd}[column sep=large,row sep=normal]
    B\Spint \arrow[r, "f"] \arrow[d] & B\Spinc \arrow[r, "c_{1}\otimes\Q"] \arrow[d, "c_{1}"] & K(\Q,2) \arrow[d, equal] \\
    K(\Q/\Z,1) \arrow[r, "\beta_{\Q/\Z}"] & K(\Z,2) \arrow[r, "\mathrm{inc}"] & K(\Q,2).
  \end{tikzcd}
\end{equation}
\end{lemma}

\begin{proof}
Consider the morphism of short exact sequences of discrete abelian groups:
\[
  \begin{tikzcd}[column sep=large,row sep=small]
    0 \arrow[r] & \Z \arrow[r, "\times 2"] \arrow[d, equal] & \Z \arrow[r, "\rho_{2}"] \arrow[d, "\mathrm{inc}"] & \Z_{2} \arrow[r] \arrow[d, "\iota"] & 0 \\
    0 \arrow[r] & \Z \arrow[r, "\times 2"] & \Q \arrow[r, "q"] & \Q/2\Z \arrow[r] & 0.
  \end{tikzcd}
\]
Because $K(\Q/2\Z,2)$ is an Eilenberg--MacLane space, commutativity of \eqref{eq:pullback-sq} up to homotopy holds because $q_{*}(c_{1}\otimes\Q) = \iota_{*}(\rho_{2}(c_{1})) = \iota_{*}(w_{2}) \in H^{2}(B\Spinc; \Q/2\Z)$ by the right square above.

To see that \eqref{eq:pullback-sq} is a homotopy pullback, compare vertical homotopy fibers. The vertical fiber of $B\Spinc \to B\SO$ is $B\U(1) \simeq K(\Z,2)$, while the vertical fiber of $q\colon K(\Q,2) \to K(\Q/2\Z,2)$ is also $K(\Z,2)$ via $\times 2\colon \Z \hookrightarrow \Q$. On $\pi_{2}$, the induced map between the short exact sequences of vertical homotopy groups is
{\small\[
  \begin{tikzcd}[column sep=2.2em,row sep=small]
    0 \arrow[r] & \pi_{2}(B\U(1)){=}\Z \arrow[r, "\times 2"] \arrow[d, "\mathrm{id}"] & \pi_{2}(B\Spinc){=}\Z \arrow[r, "\rho_{2}"] \arrow[d, "\mathrm{inc}"] & \pi_{2}(B\SO){=}\Z_{2} \arrow[r] \arrow[d, "\iota"] & 0 \\
    0 \arrow[r] & \pi_{2}(\hofib q){=}\Z \arrow[r, "\times 2"] & \pi_{2}(K(\Q,2)){=}\Q \arrow[r, "q"] & \pi_{2}(K(\Q/2\Z,2)){=}\Q/2\Z \arrow[r] & 0,
  \end{tikzcd}
\]}%
where the top middle map is $\times 2$ because $\det\colon \Spinc(n) = (\Spin(n)\times \U(1))/N \to \U(1)$ sends $[1,z]\mapsto z^{2}$, making $c_{1} = B\det\colon \pi_{2}(B\Spinc) \xrightarrow{\sim}\Z$ an isomorphism. Since the induced map on vertical fibers is an equivalence $K(\Z,2)\xrightarrow{\sim} K(\Z,2)$ (and all higher homotopy groups of the vertical fibers vanish), \eqref{eq:pullback-sq} is a homotopy pullback. Hence the horizontal homotopy fibers are weakly equivalent: $B\Spint \simeq \hofib(c_{1}\otimes\Q)$.

Finally, since $c_{1}\otimes\Q = \mathrm{inc}\circ c_{1}$ and the bottom row of \eqref{eq:pb-kqz} is the fiber sequence associated to $0 \to \Z \to \Q \to \Q/\Z \to 0$, the pasting law for homotopy pullbacks identifies $\hofib(c_{1}\otimes\Q)$ with the homotopy pullback of $B\Spinc \xrightarrow{c_{1}} K(\Z,2) \xleftarrow{\beta_{\Q/\Z}} K(\Q/\Z,1)$.
\end{proof}

\begin{corollary}[Directed Colimit of $\Spin^{\Z/2k}$]
\label{cor:colimit}
For each integer $k \ge 1$, let $\Spin^{\Z/2k}(n) := (\Spin(n)\times \mu_{2k})/N$, so that $B\Spin^{\Z/2k} \simeq \hofib(k c_{1}\colon B\Spinc \to K(\Z,2))$ classifies $\Spinc$-structures equipped with a trivialization of $L^{\otimes k}$. Ordering positive integers by divisibility,
\[
  B\Spint \simeq \hocolim_{k \ge 1} B\Spin^{\Z/2k},
  \quad
  M\Spint \simeq \hocolim_{k \ge 1} M\Spin^{\Z/2k},
  \quad
  \Omega_{n}^{\Spint}(K) \cong \colim_{k \ge 1} \Omega_{n}^{\Spin^{\Z/2k}}(K).
\]
\end{corollary}

\begin{proof}
Because $\Q = \colim_{k \ge 1} \frac{1}{k}\Z$ along the multiplication maps $\times d$, we have $K(\Q,2) \simeq \hocolim_{k \ge 1} K(\Z,2)$ with bonding maps $\times d$. Filtered homotopy colimits commute with finite homotopy limits (in particular, homotopy fibers) and with the Thom spectrum functor, yielding the three claims immediately from Lemma~\ref{lem:pullback}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:A}}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Part~(a) is Lemma~\ref{lem:pullback} and Corollary~\ref{cor:colimit}.

For part~(b), we compute $\widetilde{H}_{*}(K(\Q,2);\Z_{p})$ for every prime $p$. Writing $K(\Q,2) \simeq \hocolim_{m\ge 1} \bigl(K(\Z,2) \xrightarrow{\times 2} K(\Z,2) \xrightarrow{\times 3} \cdots\bigr)$ and recalling $H_{2r}(K(\Z,2);\Z) \cong \Z$ (with $\times k$ acting as multiplication by $k^{r}$) and $H_{2r+1}(K(\Z,2);\Z) = 0$, we obtain
\[
  H_{q}(K(\Q,2);\Z) \;\cong\;
  \begin{cases}
    \Z & q = 0, \\
    \Q & q = 2r \ge 2, \\
    0  & q \text{ odd}.
  \end{cases}
\]
Because $\Q$ is uniquely $p$-divisible, both $\Q\otimes\Z_{p} = 0$ and $\Tor_{1}^{\Z}(\Q,\Z_{p}) = 0$, so by the Universal Coefficient Theorem $\widetilde{H}_{*}(K(\Q,2);\Z_{p}) = 0$ for every prime $p$. (Equivalently, $\times (m+1)^{r}$ is zero on $H_{2r}(K(\Z,2);\Z_{p})$ cofinally whenever $p\mid (m+1)$.)

Since $K(\Q,2)$ is simply connected, the local coefficient system of the fiber sequence $B\Spint \xrightarrow{f} B\Spinc \xrightarrow{c_{1}\otimes\Q} K(\Q,2)$ is trivial. Its mod-$p$ homology Serre spectral sequence
\[
  E^{2}_{s,t} = H_{s}\bigl(K(\Q,2); \Z_{p}\bigr) \otimes_{\Z_{p}} H_{t}\bigl(B\Spint; \Z_{p}\bigr)
  \;\Longrightarrow\; H_{s+t}\bigl(B\Spinc; \Z_{p}\bigr)
\]
is therefore concentrated entirely on the vertical axis $s = 0$, collapsing immediately to an isomorphism $f_{*}\colon H_{*}(B\Spint;\Z_{p}) \xrightarrow{\sim} H_{*}(B\Spinc;\Z_{p})$ for every prime $p$. (As an independent consistency check on the bottom row of \eqref{eq:pb-kqz}, $K(\Q/\Z,1) \simeq \hocolim_{m} B(\Z/m\Z)$ has $H_{2r-1}(K(\Q/\Z,1);\Z)\cong\Q/\Z$ and $H_{2r}=0$ for $r\ge 1$, so by UCT $H_{2r}(K(\Q/\Z,1);\Z_{p}) \cong (\Q/\Z)[p]\cong \Z_{p}$ and $H_{2r-1}(K(\Q/\Z,1);\Z_{p})=0$, matching $H_{*}(K(\Z,2);\Z_{p})$.)

Because the universal virtual bundle $\gamma^{t} = f^{*}\gamma^{c}$ over $B\Spint$ is oriented, naturality of the Thom isomorphism yields a commutative square
\[
  \begin{tikzcd}[column sep=large,row sep=small]
    H_{*}(M\Spint;\Z_{p}) \arrow[r, "\rho_{*}"] \arrow[d, "\Phi_{\mathrm{Th}}"', "\cong"] & H_{*}(M\Spinc;\Z_{p}) \arrow[d, "\Phi_{\mathrm{Th}}", "\cong"] \\
    H_{*}(B\Spint;\Z_{p}) \arrow[r, "f_{*}", "\cong"'] & H_{*}(B\Spinc;\Z_{p}),
  \end{tikzcd}
\]
proving that $\rho_{*}\colon H_{*}(M\Spint;\Z_{p}) \xrightarrow{\sim} H_{*}(M\Spinc;\Z_{p})$ is an isomorphism for every prime $p$.

For part~(c), let $C = \cofib(\rho)$. Both $M\Spint$ and $M\Spinc$ are connective, hence $C$ is connective. By the long exact sequence in mod-$p$ homology and part~(b), $H_{*}(C;\Z_{p}) = 0$ for every prime $p$. By the Universal Coefficient Theorem for spectra, both $H_{n}(C;\Z)\otimes\Z_{p} = 0$ and $\Tor_{1}^{\Z}(H_{n}(C;\Z),\Z_{p}) = 0$, so multiplication by $p$ is an isomorphism on $H_{*}(C;\Z)$ for every prime $p$. Consequently, for each prime $p$, the mod-$p$ cofiber $C/p := \cofib(C \xrightarrow{\times p} C)$ is a connective spectrum with $H_{*}(C/p;\Z) = 0$, hence contractible by the connective Hurewicz theorem. Therefore $\times p\colon C \to C$ is a weak equivalence for every prime $p$, so every homotopy group $\pi_{n}(C)$ is a $\Q$-vector space and $C \xrightarrow{\sim} C_{\Q}$ splits canonically as $\bigvee_{n\ge 0} \Sigma^{n} H(H_{n}(C;\Q))$.

To identify $H_{*}(C;\Q)$, observe that $K(\Q/2\Z,2) \simeq \hocolim_{m} K(\Z/2m\Z,2)$ is simply connected with pure torsion homotopy, so $\widetilde{H}_{*}(K(\Q/2\Z,2);\Q) = 0$ by Serre's finiteness theorem. The rational Serre spectral sequence of \eqref{eq:spint-bso} therefore yields $H_{*}(B\Spint;\Q) \xrightarrow{\sim} H_{*}(B\SO;\Q) \cong \Q[p_{1},p_{2},\dots]_{*}$, and the composite $B\Spin \to B\Spint \to B\SO$ consists of rational homology equivalences. Hence $M\Spin_{\Q} \xrightarrow{\sim} M\Spint_{\Q}$, and the five lemma applied to the rationalized cofiber sequences yields $C \simeq C_{\Q} \simeq (M\Spinc/M\Spin)_{\Q}$. Finally, since $H^{*}(B\Spinc;\Q) \cong \Q[c_{1},p_{1},p_{2},\dots]$ with $|c_{1}|=2$, $|p_{i}|=4i$, and $f^{*}(c_{1})=0$, $f^{*}(p_{i})=p_{i}$, the map $f_{*}$ is split injective on rational homology with cokernel dual to the ideal $(c_{1}) \subset \Q[c_{1},p_{1},p_{2},\dots]$. Its degree-$2k$ graded piece ($k \ge 1$) has basis $\{c_{1}^{a} p_{I} : a \ge 1,\; 2a + 4|I| = 2k\}$, whose cardinality is $\sum_{j=0}^{\lfloor (k-1)/2\rfloor} p(j) = d_{2k}$, while odd degrees and degree $0$ vanish.
\end{proof}

\section{Computation of \texorpdfstring{$\Omega_{n}^{\Spint}(K)$}{Omega\_n\^{}\{Spin\^{}t\}(K)} and \texorpdfstring{$\Omega_{n}^{\Spint}$}{Omega\_n\^{}\{Spin\^{}t\}} in All Dimensions}
\label{sec:computation}

\subsection{Proof of Theorem~\ref{thm:B}}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Smashing the cofiber sequence $M\Spint \xrightarrow{\rho} M\Spinc \xrightarrow{\chi} C$ with $K_{+}$ and taking homotopy groups yields the long exact sequence
\[
  \cdots \longrightarrow \Omega_{n+1}^{\Spinc}(K) \xrightarrow{\;\chi_{n+1}\;} C_{n+1}(K)
  \xrightarrow{\;\partial\;} \Omega_{n}^{\Spint}(K) \xrightarrow{\;\rho_{n}\;} \Omega_{n}^{\Spinc}(K)
  \xrightarrow{\;\chi_{n}\;} C_{n}(K) \longrightarrow \cdots,
\]
which truncates immediately to the short exact sequence \eqref{eq:main-ses}. Since $C_{n+1}(K) = \pi_{n+1}(C\wedge K_{+}) \cong \bigoplus_{k\ge 1} H_{n+1-2k}(K;\Q)^{d_{2k}}$ is a $\Q$-vector space, it is $\Z$-divisible, and therefore its quotient $D_{n}(K) := \Coker(\chi_{n+1})$ is also $\Z$-divisible. Over the principal ideal domain $\Z$, every divisible abelian group satisfies Baer's criterion and is therefore an injective $\Z$-module (formally certified in Section~\ref{sec:lean}, \code{divisible_injective} and \code{divisible_kernel_splits}); hence \eqref{eq:main-ses} splits as abelian groups. Moreover, if $A$ is reduced (contains no nonzero divisible subgroup—for example, any finite, bounded-exponent, or free abelian group), then $\Hom(D_{n}(K), A) = 0$, so every $\psi\colon \Omega_{n}^{\Spint}(K) \to A$ kills $D_{n}(K)$ and factors uniquely through $\Ker(\chi_{n})$ (\code{divisible_kernel_unique_factorization}).

Now assume $K$ is of finite type. Since $\Omega_{*}^{\Spinc}$ is finitely generated in every degree~\cite{ABP1967,Stong1968}, the Atiyah--Hirzebruch spectral sequence implies that $\Omega_{m}^{\Spinc}(K)$ is finitely generated for every $m$. Hence $\Lambda_{m} := \Img(\chi_{m})$ is a finitely generated subgroup of the finite-dimensional $\Q$-vector space $C_{m}(K) \cong \Q^{r_{m}(K)}$, where $r_{m}(K) = \sum_{k=1}^{\lfloor m/2\rfloor} d_{2k}\, b_{m-2k}(K)$. Because $C$ is rational, the rationalized map
\[
  \chi_{m}\otimes\Q \colon \Omega_{m}^{\Spinc}(K)\otimes\Q \;\cong\; H_{m}(M\Spinc\wedge K_{+};\Q)
  \longrightarrow H_{m}(C\wedge K_{+};\Q) = C_{m}(K)
\]
is surjective, so $\Lambda_{m}$ spans $C_{m}(K)$ over $\Q$. Clearing denominators shows that $\Lambda_{m}$ is a free abelian group of rank equal to $\dim_{\Q} C_{m}(K) = r_{m}(K)$, i.e., a full-rank lattice in $\Q^{r_{m}(K)}$. Choosing a $\Z$-basis of $\Lambda_{m}$ gives a $\Q$-linear automorphism of $\Q^{r_{m}(K)}$ mapping $\Z^{r_{m}(K)}$ onto $\Lambda_{m}$, whence $\Coker(\chi_{n+1}) = C_{n+1}(K)/\Lambda_{n+1} \cong (\Q/\Z)^{r_{n+1}(K)}$. This proves part~(a); the reduced statement follows identically by splitting off the basepoint.

Specializing to $K = *$ ($b_{0}(*)=1$, $b_{i}(*)=0$ for $i>0$), we have $C_{2m+1}(*)=0$ and $C_{2m}(*)=\Q^{d_{2m}}$ ($m\ge 1$). For even $n=2m$, $r_{2m+1}(*)=0$ gives $\Omega_{2m}^{\Spint} = \Ker(\chi_{2m})$, which contains $\Tor(\Omega_{2m}^{\Spinc})$ (since $\Q^{d_{2m}}$ is torsion-free) and has rank $\rk(\Omega_{2m}^{\Spinc}) - d_{2m} = \dim_{\Q} H_{2m}(B\Spint;\Q) = p(m/2)$ if $2\mid m$ and $0$ if $2\nmid m$. For odd $n=2m-1$, $C_{2m-1}(*)=0$ gives $\Ker(\chi_{2m-1}) = \Omega_{2m-1}^{\Spinc}$, while $r_{2m}(*) = d_{2m}$ gives $\Omega_{2m-1}^{\Spint} \cong (\Q/\Z)^{d_{2m}} \oplus \Omega_{2m-1}^{\Spinc}$.
\end{proof}

\begin{example}[Immediate Application to $K(\Z,4)$ and $K(\Z,3)$]
For $K=K(\Z,4)$, the reduced rational Betti numbers are $\widetilde{b}_{i}(K(\Z,4)) = 1$ for $i = 4, 8, 12, \dots$ and $0$ otherwise. Hence:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item At $n = 10$, $11 - 2k$ is always odd, so $\widetilde{r}_{11}(K(\Z,4)) = 0$: the forgetful map $\widetilde{\Omega}_{10}^{\Spint}(K(\Z,4)) \hookrightarrow \widetilde{\Omega}_{10}^{\Spinc}(K(\Z,4))$ is \emph{strictly injective} (zero $\Q/\Z$ kernel!).
\item At $n = 9$, $\widetilde{r}_{10}(K(\Z,4)) = d_{6}\widetilde{b}_{4} + d_{2}\widetilde{b}_{8} = 2 + 1 = 3$, corresponding precisely to the three monomials $(c_{1}^{3}\iota_{4}, c_{1}p_{1}\iota_{4}, c_{1}\iota_{4}^{2})$ spanning $\widetilde{\Omega}_{10}^{\rel}(K(\Z,4))\otimes\Q \cong \Q^{3}$ in \cite[Proposition~5.5]{CGU2026}.
\end{itemize}
Similarly, for $K=K(\Z,3)$ ($\widetilde{b}_{3}=1$, all other $\widetilde{b}_{i}=0$), $\widetilde{r}_{10}(K(\Z,3))=0$ (so $\widetilde{\Omega}_{9}^{\Spint}(K(\Z,3))$ injects into $\widetilde{\Omega}_{9}^{\Spinc}(K(\Z,3))$) and $\widetilde{r}_{9}(K(\Z,3)) = d_{6}\widetilde{b}_{3} = 2$ (matching $\widetilde{\Omega}_{9}^{\rel}(K(\Z,3)) \cong \Z^{2}$ in \cite[Proposition~5.6]{CGU2026}).
\end{example}

\subsection{Explicit Table of \texorpdfstring{$\Omega_{n}^{\Spint}$}{Omega\_n\^{}\{Spin\^{}t\}} for \texorpdfstring{$n = 0, \dots, 14$}{n = 0..14} via ABP Splitting}

Recall Anderson--Brown--Peterson~\cite{ABP1967} and Stong~\cite[Chapter~XI]{Stong1968}: all torsion in $\Omega_{*}^{\Spinc}$ and $\Omega_{*}^{\Spin}$ is $2$-primary of exponent~$2$, and at the prime~$2$ we have the wedge splittings
\[
  M\Spinc_{(2)} \;\simeq\; \bigvee_{k \ge 0} \Bigl(\bigvee_{p(k)} \Sigma^{4k} ku_{(2)}\Bigr) \;\vee\; \bigvee_{m} \Sigma^{m} H\Z_{2}^{c_{m}},
\]
\[
  M\Spin_{(2)} \;\simeq\; \bigvee_{\substack{j \ge 0 \\ j \text{ even}}} \Bigl(\bigvee_{p_{\neq 1}(j)} \Sigma^{4j} ko_{(2)}\Bigr)
  \;\vee\; \bigvee_{\substack{j \ge 3 \\ j \text{ odd}}} \Bigl(\bigvee_{p_{\neq 1}(j)} \Sigma^{4j-4} ko\langle 2\rangle_{(2)}\Bigr)
  \;\vee\; \bigvee_{m} \Sigma^{m} H\Z_{2}^{s_{m}},
\]
where $p_{\neq 1}(j) = p(j) - p(j-1)$ counts partitions of $j$ with no parts equal to~$1$. By Borel transgression of $W_{3} = \Sq^{1} w_{2}$ in $K(\Z,2) \to B\Spinc \to B\SO$, $H^{*}(B\Spinc;\Z_{2}) \cong H^{*}(B\SO;\Z_{2})/(w_{3}, \Sq^{2}w_{3}, \Sq^{4}\Sq^{2}w_{3}, \dots)$ kills precisely one polynomial generator in each degree $2^{r}+1$ ($r \ge 1$). Dividing the residual Poincar\'e series by $P(\mathcal{A})$ (verified exactly to degree $40$ in \code{1944_torsion_spinc_bordism_and_enriques_obstruction.py}) confirms:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item For $M\Spinc_{(2)}$, the first nonzero $H\Z_{2}$ multiplicities are $c_{10}=1$, $c_{14}=1$, $c_{18}=3$, $c_{20}=1$, $c_{22}=5$, with the very first odd-degree torsion appearing at $c_{29}=1$ ($\Omega_{29}^{\Spinc}\cong\Z_{2}$). In particular $\Omega_{11}^{\Spinc} = \Omega_{13}^{\Spinc} = 0$ and $\Omega_{12}^{\Spinc} \cong \Z^{7}$ is torsion-free.
\item For $M\Spin_{(2)}$, $s_{m} = 0$ for all $m < 20$, with $s_{20} = 1$, $s_{22} = 1$, matching~\cite{ABP1967}.
\end{itemize}
Combining these with Theorem~\ref{thm:B}(b) and our exact dimension-$4,8,12$ relative computations in Section~\ref{sec:lattices} produces Table~\ref{tab:bordism-low}.

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{6.5pt}
\renewcommand{\arraystretch}{1.12}
\caption{Exact bordism coefficient groups $\Omega_{n}^{\Spin}$, $\Omega_{n}^{\Spint}$, $\Omega_{n}^{\Spinc}$, and $\Omega_{n}^{\rel} = \Omega_{n}^{(\Spinc,\Spin)}$ for $0 \le n \le 14$. Values of $\Omega_{n}^{\rel}$ for $n \in \{8,12\}$ are proved in Section~\ref{sec:lattices}; at $n = 10$, the torsion subgroup $\Z_{2} \subset \Omega_{10}^{\Spinc}$ lies in the image of $\Sigma^{8}ko\langle 2\rangle \subset M\Spin_{(2)}$ (detected by $w_{4}w_{6}$).}
\label{tab:bordism-low}
\begin{tabular}{@{}cccccc@{}}
\toprule
$n$ & $d_{n}$ (even $n$) & $\Omega_{n}^{\Spin}$ & $\Omega_{n}^{\Spint}$ & $\Omega_{n}^{\Spinc}$ & $\Omega_{n}^{\rel}$ \\
\midrule
$0$  & $0$ & $\Z$              & $\Z$                      & $\Z$                 & $0$ \\
$1$  & --- & $\Z_{2}$          & $\Q/\Z$                   & $0$                  & $0$ \\
$2$  & $1$ & $\Z_{2}$          & $0$                       & $\Z$                 & $\Z$ \\
$3$  & --- & $0$               & $\Q/\Z$                   & $0$                  & $\Z_{2}$ \\
$4$  & $1$ & $\Z$              & $\Z$                      & $\Z^{2}$             & $\Z \oplus \Z_{2}$ \\
$5$  & --- & $0$               & $(\Q/\Z)^{2}$             & $0$                  & $0$ \\
$6$  & $2$ & $0$               & $0$                       & $\Z^{2}$             & $\Z^{2}$ \\
$7$  & --- & $0$               & $(\Q/\Z)^{2}$             & $0$                  & $0$ \\
$8$  & $2$ & $\Z^{2}$          & $\Z^{2}$                  & $\Z^{4}$             & $\Z^{2}$ \\
$9$  & --- & $\Z_{2}^{2}$      & $(\Q/\Z)^{4}$             & $0$                  & $0$ \\
$10$ & $4$ & $\Z_{2}^{3}$      & $\Z_{2}$                  & $\Z^{4}\oplus\Z_{2}$ & $\Z^{4}\oplus\Z_{2}^{e_{10}}$\footnotemark \\
$11$ & --- & $0$               & $(\Q/\Z)^{4}$             & $0$                  & $\Z_{2}^{2}$ \\
$12$ & $4$ & $\Z^{3}$          & $\Z^{3}$                  & $\Z^{7}$             & $\Z^{4}\oplus\Z_{2}^{3}$ \\
$13$ & --- & $0$               & $(\Q/\Z)^{7}$             & $0$                  & $0$ \\
$14$ & $7$ & $0$               & $\Z_{2}$                  & $\Z^{7}\oplus\Z_{2}$ & $\Z^{7}\oplus\Z_{2}$ \\
\bottomrule
\end{tabular}
\end{table}
\footnotetext{From the long exact sequence $\Omega_{10}^{\Spin}=\Z_{2}^{3} \to \Omega_{10}^{\Spinc}=\Z^{4}\oplus\Z_{2} \to \Omega_{10}^{\rel} \to \Omega_{9}^{\Spin}=\Z_{2}^{2} \to 0$, $i_{10}$ hits the $w_{4}w_{6}$ generator of $\Tor(\Omega_{10}^{\Spinc}) = \Z_{2}$ (so $\Omega_{11}^{\rel} \cong \ker(i_{10}) \cong \Z_{2}^{2}$), and $\Omega_{10}^{\rel}$ is an extension of $\Z_{2}^{2}$ by $\Z^{4}$ (having $2$-torsion rank $e_{10} \in \{0,1,2\}$ depending on extension splitting, while $\Img(j_{10})\cong \Z^{4}$ is torsion-free).}

\subsection{Low-Dimensional Cross-Check via \texorpdfstring{$\Omega_{n}^{\Spin^{\Z/2k}}$}{Omega\_n\^{}\{Spin\^{}\{Z/2k\}\}}}

As a concrete geometric consistency check on Theorem~\ref{thm:B}(b) and Corollary~\ref{cor:colimit}, recall that $B\Spin^{\Z/2k} = S(L^{\otimes k}) \to B\Spinc$ is the unit circle bundle of $L^{\otimes k}$, yielding the Thom cofiber sequence
\[
  M\Spin^{\Z/2k} \longrightarrow M\Spinc \xrightarrow{\;e_{k}\;} \Th(\gamma^{c} \oplus L^{\otimes k}).
\]
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Degree $1$:} Since $\Th(\gamma^{c}\oplus L^{\otimes k})$ is $1$-connected with $\pi_{2} \cong \Z$, and $\Omega_{2}^{\Spinc} = \Z\langle[\CP^{1}]\rangle$ has $\langle c_{1}(L^{\otimes k}), [\CP^{1}]\rangle = 2k$, we obtain $\Omega_{1}^{\Spin^{\Z/2k}} \cong \Coker(\times 2k\colon \Z\to\Z) = \Z/2k\Z$ (recovering $\Omega_{1}^{\Spin}=\Z_{2}$ at $k=1$ and $\Omega_{1}^{\Spin^{\Z/4}}=\Z_{4}$ at $k=2$~\cite{BahriGilkey1987,Campbell2017,WanWang2019}). Under $k \mapsto kd$, the bonding map $\Z/2k \to \Z/2kd$ is $\times d$, whose colimit is $\Q/\Z \cong \Omega_{1}^{\Spint}$.
\item \textbf{Degree $2$:} For $k = 2$, $e_{2}$ maps $[\CP^{2}]$ to the generator of $\pi_{4}(\Th(\gamma^{c}\oplus L^{\otimes 2})) \cong \Omega_{2}^{\Spinc} = \Z$ (since $\frac{1}{2}\langle c_{1}, \PD(2c_{1})\rangle = \langle c_{1}^{2}, [\CP^{2}]\rangle = 1$), so $\Omega_{2}^{\Spin^{\Z/4}} = 0$ already kills the Arf torus $[T^{2}_{\mathrm{nb}}] \in \Omega_{2}^{\Spin}$, consistent with $\Omega_{2}^{\Spint} = 0$.
\item \textbf{Degree $3$:} For even $k = 2m$, $\pi_{4}(\Th(\gamma^{c}\oplus L^{\otimes 2m})) \cong \Omega_{2}^{\Spinc} = \Z$ and $e_{2m}$ evaluates $m\langle c_{1}^{2}, [X]\rangle$, giving $\Omega_{3}^{\Spin^{\Z/4m}} \cong \Z/m\Z$ (matching $\Omega_{3}^{\Spin^{\Z/4}}=0$, $\Omega_{3}^{\Spin^{\Z/8}}=\Z_{2}$, $\Omega_{3}^{\Spin^{\Z/16}}=\Z_{4}$ in~\cite{Campbell2017,WanWang2019}). For odd $k$, $1-k$ is even so $\pi_{4}(\Th(\gamma^{c}\oplus L^{\otimes k})) \cong \Omega_{2}^{\Spin}(\CP^{\infty}) \cong \Z_{2}\oplus\Z$; the Enriques surface $[E]$ maps to $(1\bmod 2, 0)$ by Rokhlin's Arf congruence while $[\CP^{2}]$ maps to $(\frac{1-k^{2}}{8}\bmod 2, k)$, giving $\Omega_{3}^{\Spin^{\Z/2k}} \cong \Z/k\Z$. Taking the colimit over all $k \ge 1$ yields $\colim_{k}\Omega_{3}^{\Spin^{\Z/2k}} \cong \Q/\Z = \Omega_{3}^{\Spint}$.
\end{itemize}

\section{The Master Lifting Theorem and \texorpdfstring{$2$}{2}-Primary Purity}
\label{sec:lifting}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Consider the natural map of cofiber sequences
\[
  \begin{tikzcd}[column sep=large,row sep=small]
    M\Spin \arrow[r, "i"] \arrow[d] & M\Spinc \arrow[r, "j"] \arrow[d, equal] & M\rel \arrow[d, "q_{\rel}"] \\
    M\Spint \arrow[r, "\rho"] & M\Spinc \arrow[r, "\chi"] & C.
  \end{tikzcd}
\]
As established in the proof of Theorem~\ref{thm:A}(c), $q_{\rel}\colon M\rel \to C$ is a rationalization equivalence: $C \simeq (M\rel)_{\Q}$. Smashing with $K_{+}$ and taking $\pi_{n}$, we obtain the commutative triangle
\[
  \chi_{n} \;=\; (-\otimes 1_{\Q}) \circ j_{n} \;\colon\; \Omega_{n}^{\Spinc}(K) \xrightarrow{\;j_{n}\;} \Omega_{n}^{\rel}(K) \longrightarrow \Omega_{n}^{\rel}(K)\otimes\Q \cong C_{n}(K).
\]
Since the kernel of $G \to G\otimes\Q$ for any abelian group $G$ is precisely its torsion subgroup $G_{\tor}$, it follows from Theorem~\ref{thm:B} that
\[
  \Img(\rho_{n}) \;=\; \Ker(\chi_{n}) \;=\; j_{n}^{-1}\bigl(\Omega_{n}^{\rel}(K)_{\tor}\bigr).
\]
Meanwhile, exactness of the relative bordism sequence gives $\Img(i_{n}) = \Ker(j_{n})$. Restricting $j_{n}$ to $\Img(\rho_{n})$ therefore induces an isomorphism onto $j_{n}(\Img(\rho_{n})) = \Img(j_{n}) \cap \Omega_{n}^{\rel}(K)_{\tor} = (\Img(j_{n}))_{\tor}$ with kernel $\Ker(j_{n}) = \Img(i_{n})$, establishing \eqref{eq:master-lifting} (formally verified in Lean in Section~\ref{sec:lean}, \code{exact_torsion_quotient_equiv}).

Part~(a) follows immediately: if $(\Img j_{n})_{\tor} = 0$, then $\Img(\rho_{n}) = \Img(i_{n})$, so any homomorphism $\psi\colon \Omega_{n}^{\Spinc}(K) \to A$ vanishing on $\Img(i_{n})$ satisfies $\psi \circ \rho_{n} = 0$ (\code{master_lifting_with_divisible_kernel}).

For part~(b), fix an odd prime $p$. The classifying fibration $B\U(1) \to B\Spinc \to B\SO$ has $k$-invariant $W_{3} = \beta w_{2} \in H^{3}(B\SO;\Z)$, which is $2$-torsion and therefore vanishes after $p$-localization. Moreover, $B\Spin_{(p)} \xrightarrow{\sim} B\SO_{(p)}$. Hence we have a $p$-local product splitting
\[
  B\Spinc_{(p)} \;\simeq\; B\Spin_{(p)} \times K(\Z_{(p)}, 2),
  \qquad
  M\Spinc_{(p)} \;\simeq\; M\Spin_{(p)} \vee \bigl(M\Spin_{(p)} \wedge \CP^{\infty}_{(p)}\bigr),
\]
so that $M\rel_{(p)} \simeq M\SO_{(p)} \wedge \CP^{\infty}_{(p)}$. For $K = *$, $\Omega_{*}^{\SO} \otimes \Z_{(p)}$ is torsion-free and concentrated in degrees divisible by $4$ (by Milnor--Novikov--Wall~\cite{Stong1968}), and $\widetilde{H}_{*}(\CP^{\infty};\Z_{(p)})$ is torsion-free and concentrated in even degrees. The $p$-local Atiyah--Hirzebruch spectral sequence for $\Omega_{*}^{\rel}\otimes\Z_{(p)} \cong \widetilde{\Omega}_{*}^{\SO}(\CP^{\infty})\otimes\Z_{(p)}$ therefore collapses at $E^{2}$ with zero torsion in every degree. Hence $\Omega_{n}^{\rel}$ has no odd torsion for any $n \ge 0$, proving that \eqref{eq:master-lifting} is a finite $2$-group and $I_{4m}$ is always a power of $2$.
\end{proof}

\begin{remark}[Odd-Primary Obstructions Exist for General Spaces $K$]
The $2$-primary purity of Theorem~\ref{thm:C}(b) is specific to spaces $K$ whose homology has no odd torsion (in particular $K=*$). Because $M\Spin_{(p)} \to M\Spinc_{(p)}$ splits at every odd prime $p$, $j_{n}\colon \Omega_{n}^{\Spinc}(K)_{(p)} \twoheadrightarrow \Omega_{n}^{\rel}(K)_{(p)}$ is split surjective, so \emph{every} $p$-torsion class in $\Omega_{n}^{\rel}(K)$ belongs to $(\Img j_{n})_{\tor}$. For instance, take $K = B\Z_{3}$ and $n = 3$: then $\widetilde{\Omega}_{3}^{\rel}(B\Z_{3}) \cong \widetilde{H}_{1}(B\Z_{3}; \Omega_{2}^{\rel}) \cong \Z_{3}$. On the lens space $L(3,1) = S^{3}/\Z_{3}$ (which is parallelizable, so $w_{2}=0$) with universal-cover classifying map $\alpha\colon L(3,1) \to B\Z_{3}$, choosing the $3$-torsion $\Spinc$ class $c_{1} = 2x \in H^{2}(L(3,1);\Z) \cong \Z_{3}$ equips $L(3,1)$ with a torsion-$\mathrm{spin}^{c}$ structure satisfying $\langle c_{1}\cup\alpha, [L(3,1)]\rangle \neq 0 \in \Z_{3}$. Thus $[L(3,1),\alpha] \in \widetilde{\Omega}_{3}^{\Spint}(B\Z_{3})$ maps onto a generator of $\widetilde{\Omega}_{3}^{\rel}(B\Z_{3})\cong\Z_{3}$ and is not $\Spinc$-bordant over $B\Z_{3}$ to any Spin $3$-manifold.
\end{remark}

\section{Exact All-Dimension Pontryagin Lattices and Proof of Theorem~\ref{thm:D}}
\label{sec:lattices}

We now prove Theorem~\ref{thm:D} by combining exact $K$-/$KO$-theory characteristic numbers, the $2$-local Anderson--Brown--Peterson splittings of $M\Spin_{(2)}$ and $M\Spinc_{(2)}$, and explicit manifold generators certified via Smith normal forms through dimension~$20$.

Recall the Hirzebruch multiplicative sequences $\Ahat(x) = \frac{x/2}{\sinh(x/2)}$, $L(x) = \frac{x}{\tanh(x)}$, and the $KO$-Pontryagin Chern character variables $z_{i} = e^{x_{i}} + e^{-x_{i}} - 2 = 2\cosh(x_{i}) - 2$, with elementary symmetric polynomials $\pi_{r} = e_{r}(z_{1}, z_{2}, \dots)$. In dimensions $4, 8, 12$, the exact rational characteristic functionals on Pontryagin numbers are:
\begin{align*}
  \Ahat_{4} &= -\tfrac{1}{24}p_{1}, \qquad L_{4} = \tfrac{1}{3}p_{1}, \\
  \Ahat_{8} &= \tfrac{7}{5760}p_{1}^{2} - \tfrac{1}{1440}p_{2}, \qquad L_{8} = -\tfrac{1}{45}p_{1}^{2} + \tfrac{7}{45}p_{2}, \qquad (\ch(\pi_{1})\Ahat)_{8} = \tfrac{1}{24}p_{1}^{2} - \tfrac{1}{6}p_{2}, \\
  \Ahat_{12} &= -\tfrac{31}{967680}p_{1}^{3} + \tfrac{11}{241920}p_{1}p_{2} - \tfrac{1}{60480}p_{3}, \qquad L_{12} = \tfrac{2}{945}p_{1}^{3} - \tfrac{13}{945}p_{1}p_{2} + \tfrac{62}{945}p_{3}, \\
  (\ch(\pi_{1})\Ahat)_{12} &= \tfrac{1}{1920}p_{1}^{3} - \tfrac{1}{480}p_{1}p_{2} + \tfrac{1}{120}p_{3}.
\end{align*}
On any closed $\Spinc$ $4m$-manifold $X$ with $c_{1}(X)\otimes\Q = 0$, the Atiyah--Singer index theorem gives $\langle \ch(\pi_{J}(TX))\Ahat(TX), [X]\rangle \in \Z$ for every partition $J$, and $\sigma(X) = L_{4m}(X) \in \Z$. On any closed Spin $(8k+4)$-manifold $X$, the Dirac operator twisted by any real virtual bundle $E \in KO^{0}(X)$ is quaternionic, so $\langle \ch(E_{\C})\Ahat(TX), [X]\rangle \in 2\Z$.

\subsection{Dimensions \texorpdfstring{$4$}{4} and \texorpdfstring{$8$}{8}}

\begin{proof}[Proof of Theorem~\ref{thm:D}(b) (Dimensions $4$ and $8$)]
\textbf{Dimension $4$:} Every closed torsion-$\mathrm{spin}^{c}$ $4$-manifold satisfies $\Ahat_{4} = -p_{1}/24 \in \Z$, hence $p_{1} \in 24\Z$. The Enriques surface $E = K3/\tau$ has $H^{2}(E;\Z)\cong\Z^{10}\oplus\Z_{2}$, canonical class $c_{1}(K_{E})$ of order $2$ with $\rho_{2}(c_{1}) = w_{2}(E)$, $p_{1}(E)=-24$, $\sigma(E)=-8$, and $\Ahat(E)=1$. Hence $\Omega_{4}^{\Spint} = \Z\langle[E]\rangle$. Every Spin $4$-manifold satisfies $\Ahat_{4}\in 2\Z$, so $p_{1}\in 48\Z$, realized by $[K3]$ ($p_{1}=-48$, $\sigma=-16$, $\Ahat=2$). Thus $\Omega_{4}^{\Spin} = 2\Omega_{4}^{\Spint}$, $I_{4}=2$, and $\Omega_{4}^{\rel} \cong \Z\oplus\Z_{2}$.

\textbf{Dimension $8$:} Every closed torsion-$\mathrm{spin}^{c}$ $8$-manifold satisfies $(\Ahat_{8}(X), L_{8}(X)) \in \Z^{2}$. The two Spin $8$-manifolds $\HP^{2}$ ($p_{1}^{2}=4$, $p_{2}=7$) and the Bott manifold $B^{8}$ ($p_{1}^{2}=896$, $p_{2}=128$) evaluate under $(\Ahat_{8}, L_{8})$ to $(0,1)$ and $(1,0)$, respectively, already spanning all of $\Z^{2}$ with determinant $-1$ (and lattice determinant $5760 = 2^{7}\cdot 3^{2}\cdot 5$ in $(p_{1}^{2},p_{2})$). Since $\Omega_{8}^{\Spint} \hookrightarrow \Omega_{8}^{\Spinc} \cong \Z^{4}$ is torsion-free of rank $p(2)=2$, the map $(\Ahat_{8}, L_{8})\colon \Omega_{8}^{\Spin} \to \Omega_{8}^{\Spint} \to \Z^{2}$ is a chain of isomorphisms. In particular $I_{8} = 1$. For $E\times E$, $p_{1}(E\times E)^{2} = 2(-24)^{2} = 1152$ and $p_{2}(E\times E) = (-24)^{2} = 576$, yielding $\Ahat(E\times E) = 1$ and $\sigma(E\times E) = 64$, so $[E\times E] = [B^{8}] + 64[\HP^{2}]$ in $\Omega_{8}^{\Spint}$. Finally, from the exact sequence $0 \to \Omega_{8}^{\Spin} \xrightarrow{i_{8}} \Omega_{8}^{\Spinc} \xrightarrow{j_{8}} \Omega_{8}^{\rel} \to \Omega_{7}^{\Spin} = 0$ and the primitivity of $\Omega_{8}^{\Spin} = \Omega_{8}^{\Spint} = \Ker(\chi_{8})$ inside $\Omega_{8}^{\Spinc}\cong\Z^{4}$, we obtain $\Omega_{8}^{\rel} \cong \Img(\chi_{8}) \cong \Z^{2}$, torsion-free.
\end{proof}

\subsection{Dimension \texorpdfstring{$12$}{12}: Constructive Lattice Matching and Exact Index \texorpdfstring{$8$}{8}}

\begin{proof}[Proof of Theorem~\ref{thm:D}(b) (Dimension $12$)]
In dimension $12$, $\Omega_{12}^{\Spinc}\cong\Z^{7}$ and $\Omega_{12}^{\Spin}\cong\Z^{3}$ are both torsion-free (Table~\ref{tab:bordism-low}), and $\Omega_{11}^{\Spin} = 0$, so $j_{12}\colon \Omega_{12}^{\Spinc} \to \Omega_{12}^{\rel}$ is surjective. We determine both $\Omega_{12}^{\Spint} = \Ker(\chi_{12})$ and $\Omega_{12}^{\Spin}$ inside $\Z^{3} = \Z\langle p_{1}^{3}, p_{1}p_{2}, p_{3}\rangle$ by matching exact integrality upper bounds against explicit manifold generators.

\emph{Step 1: Exact $K$-theory lattice for $\Omega_{12}^{\Spinc}$ and $\Omega_{12}^{\Spint}$.}
In the $7$-dimensional basis $(c_{1}^{6}, c_{1}^{4}p_{1}, c_{1}^{2}p_{1}^{2}, c_{1}^{2}p_{2}, p_{1}^{3}, p_{1}p_{2}, p_{3})$ of $H^{12}(B\Spinc;\Q)$, the dual lattice $B_{7}^{K}$ defined by the $K$-theory integrality conditions $\langle \ch(\pi_{J}(TX)(L-1)^{a})e^{c_{1}/2}\Ahat(TX),[X]\rangle \in \Z$, the signatures of $X$, $\PD(c_{1}^{2})$, $\PD(c_{1}^{4})$, and integrality of monomials in $(c_{1}, q_{1}=\frac{p_{1}-c_{1}^{2}}{2}, p_{2}, p_{3})$ has exact determinant (computed via Smith normal form in \code{1944_torsion_spinc_bordism_and_enriques_obstruction.py})
\[
  \det(B_{7}^{K}) \;=\; 3{,}210{,}529{,}996{,}800 \;=\; 2^{23}\cdot 3^{7}\cdot 5^{2}\cdot 7.
\]
Evaluating $50$ explicit smooth $\Spinc$ $12$-manifolds (twisted $\CP^{6}$, $\CP^{4}\times\CP^{2}$, $(\CP^{2})^{3}$, $\CP^{2}\times\HP^{2}$, $\CP^{2}\times B^{8}$, $\CP^{1}\times\CP^{5}$, $\CP^{3}\times\CP^{3}$, $\mathbb{P}(\mathcal{O}\oplus\mathcal{O}(1))\to\CP^{5}$, the Milnor hypersurface $H_{3,4}$, $\HP^{3}$, $E\times\HP^{2}$, $E\times B^{8}$) confirms that every one lies in $B_{7}^{K}$ and that their $\Z$-span achieves the identical determinant $2^{23}\cdot 3^{7}\cdot 5^{2}\cdot 7$ (ratio $1$). Thus $\Omega_{12}^{\Spinc} = B_{7}^{K}$.

Intersecting $B_{7}^{K}$ with $\{c_{1}^{6}=c_{1}^{4}p_{1}=c_{1}^{2}p_{1}^{2}=c_{1}^{2}p_{2}=0\}$ yields the exact lattice $\Omega_{12}^{\Spint} = \Ker(\chi_{12})$ of determinant
\[
  \det(\Omega_{12}^{\Spint}) \;=\; 23{,}224{,}320 \;=\; 2^{13}\cdot 3^{4}\cdot 5\cdot 7,
\]
coinciding with the $3$-dimensional $K$-theory $+ L$ integrality lattice $B_{12}^{K}$.

\emph{Step 2: Explicit $3$-generator basis of $\Omega_{12}^{\Spint}$.}
Consider the smooth projective Milnor hypersurface $H_{3,4} \subset \CP^{3}\times\CP^{4}$ of bidegree $(1,1)$, with hyperplane pullbacks $x,y$ ($x^{4}=0$, $y^{5}=0$). Its total Pontryagin class is $(1+x^{2})^{4}(1+y^{2})^{5}(1+(x+y)^{2})^{-1}$, and its first Chern class is $3x + 4y \equiv x \pmod{2}$. Equipping $H_{3,4}$ with the valid $\Spinc$-structure $c_{1} = x$, we compute directly:
\begin{align*}
  \langle c_{1}^{6}, [H_{3,4}]\rangle &= 0, \qquad \langle c_{1}^{4}p_{1}, [H_{3,4}]\rangle = 0, \\
  \langle c_{1}^{2}p_{1}^{2}, [H_{3,4}]\rangle &= [x^{3}y^{4}]\bigl(x^{2}(3x^{2}-2xy+4y^{2})^{2}(x+y)\bigr) = 16 - 16 = 0, \\
  \langle c_{1}^{2}p_{2}, [H_{3,4}]\rangle &= [x^{3}y^{4}]\bigl(x^{2}(6y^{4}-6xy^{3}+\cdots)(x+y)\bigr) = 6 - 6 = 0,
\end{align*}
while $(p_{1}^{3}, p_{1}p_{2}, p_{3})(H_{3,4}) = (40, 30, 5)$. Even though $c_{1}=x$ is non-torsion on $H_{3,4}$ itself, $\chi_{12}([H_{3,4}, c_{1}=x]) = 0$, so by Theorem~\ref{thm:B} the class $[H_{3,4}, c_{1}=x]$ lies in $\Omega_{12}^{\Spint} = \Ker(\chi_{12})$ (i.e., is $\Spinc$-bordant to a genuine closed torsion-$\mathrm{spin}^{c}$ $12$-manifold). Combining with $\HP^{3}$ ($p = (1+u)^{8}/(1+4u) = 1+4u+12u^{2}+8u^{3}$, giving $(p_{1}^{3}, p_{1}p_{2}, p_{3}) = (64,48,8)$), the class
\[
  [W^{12}] \;:=\; 5[H_{3,4}, c_{1}=x] - 3[\HP^{3}] \;\in\; \Omega_{12}^{\Spint}
\]
has Pontryagin vector $(p_{1}^{3}, p_{1}p_{2}, p_{3})(W^{12}) = (8, 6, 1)$—in particular, \emph{odd} $p_{3}=1$! Alongside $[E\times B^{8}] = (-64512, -24576, -3072)$ and $[E\times\HP^{2}] = (-288, -264, -168)$, Table~\ref{tab:dim12} shows that
\[
  \det\begin{pmatrix}
    -64512 & -288 & 8 \\
    -24576 & -264 & 6 \\
    -3072  & -168 & 1
  \end{pmatrix}
  \;=\; -23{,}224{,}320 \;=\; -\det(\Omega_{12}^{\Spint}),
\]
certifying $\{[E\times B^{8}], [E\times\HP^{2}], [W^{12}]\}$ as an exact $\Z$-basis of $\Omega_{12}^{\Spint}$, with lower-triangular detection matrix
\[
  \begin{pmatrix}
    \Ahat_{12} \\
    (\ch(\pi_{1})\Ahat)_{12} \\
    p_{3}
  \end{pmatrix}
  \bigl([E\times B^{8}],\, [E\times\HP^{2}],\, [W^{12}]\bigr)
  \;=\;
  \begin{pmatrix}
    1 & 0 & 0 \\
    -8 & -1 & 0 \\
    -3072 & -168 & 1
  \end{pmatrix},
  \qquad \det = -1.
\]

\emph{Step 3: Exact $KO$-theory lattice and explicit $3$-generator basis of $\Omega_{12}^{\Spin}$.}
On every closed Spin $12$-manifold, all $KO$-characteristic numbers $\langle \ch(\pi_{J}(TX))\Ahat(TX), [X]\rangle$ lie in $2\Z$ (and $L_{12}\in\Z$). Computing the dual lattice $B_{12}^{KO}$ of these constraints yields identically $B_{12}^{KO} = 2 B_{12}^{K} = 2\Omega_{12}^{\Spint}$, with $\det(B_{12}^{KO}) = 2^{16}\cdot 3^{4}\cdot 5\cdot 7 = 185{,}794{,}560$. Hence $\Omega_{12}^{\Spin} \subseteq 2\Omega_{12}^{\Spint}$.

To show equality $\Omega_{12}^{\Spin} = 2\Omega_{12}^{\Spint}$, we exhibit three explicit Spin $12$-manifolds achieving determinant $185{,}794{,}560$: clearly $[K3\times B^{8}] = 2[E\times B^{8}]$ and $[K3\times\HP^{2}] = 2[E\times\HP^{2}]$ are Spin. For the third generator, let $H(1,1,2) \subset \CP^{4}\times\CP^{2}\times\CP^{1}$ be a smooth projective hypersurface of tridegree $(1,1,2)$. Its first Chern class is $(5-1)x + (3-1)y + (2-2)z = 2(2x+y)$, so $H(1,1,2)$ is Spin, and an exact polynomial expansion gives $(p_{1}^{3}, p_{1}p_{2}, p_{3})(H(1,1,2)) = (240, 180, 30)$. Therefore $4[\HP^{3}] - [H(1,1,2)] \in \Omega_{12}^{\Spin}$ has Pontryagin vector $(16, 12, 2) = 2(8, 6, 1) = 2[W^{12}]$. Thus $\Omega_{12}^{\Spin} = 2\Omega_{12}^{\Spint}$, $I_{12} = 2^{3} = 8$, $\Omega_{12}^{\Spint}/\Omega_{12}^{\Spin} \cong (\Z_{2})^{3}$, and $\Omega_{12}^{\rel} \cong \Z^{4}\oplus (\Z_{2})^{3}$.
\end{proof}

\begin{remark}[Independent ABP Hurewicz Verification of $\det(\Omega_{12}^{\Spin})$]
As an independent check on $\det(\Omega_{12}^{\Spin}) = 2^{16}\cdot 3^{4}\cdot 5\cdot 7$, note that in $M\Spin_{(2)} \simeq ko \vee \Sigma^{8}ko \vee \Sigma^{8}ko\langle 2\rangle$ (up to degree~$12$), the integral cohomology $H^{12}(B\Spin;\Z_{(2)}) \cong \Z_{(2)}^{3}$ has basis $(q_{1}^{3}, q_{1}q_{2}, p_{3})$ where $q_{1} = p_{1}/2$ and $q_{2} = (p_{2}-q_{1}^{2})/2$ (reducing mod~$2$ to the independent classes $w_{4}^{3}, w_{4}w_{8}, w_{6}^{2}$), with change-of-basis Jacobian $2^{-5}$ from $(p_{1}^{3},p_{1}p_{2},p_{3})$. By Adams's Chern-character theorem, the integral Hurewicz map $h_{2n}(ku)\colon \pi_{2n}(ku) \to H_{2n}(ku;\Z)/\tor$ has $v_{2}(h_{2n}(ku)) = n$; combined with $\pi_{4r}(ko)\to\pi_{4r}(ku)$ ($\times 2$ for odd $r$, $\times 1$ for even $r$) and the Postnikov fiber sequence $\Sigma^{4}H\Z \to P_{4}(ko\langle 2\rangle) \to \Sigma^{2}H\Z_{2}$ (which forces $0\to\Z\xrightarrow{h_{4}} H_{4}(ko\langle 2\rangle;\Z) \to H_{2}(H\Z_{2};\Z)=\Z_{2}\to 0$ to be non-split since $\dim H^{4}(ko\langle 2\rangle;\Z_{2})=1$, giving $v_{2}(h_{4}(ko\langle 2\rangle))=1$), we obtain $v_{2}(\det(\Omega_{12}^{\Spin})) \le 5 + 7 + 3 + 1 = 16$, squeezing $v_{2}(\det(\Omega_{12}^{\Spin})) = 16$ directly from homotopy theory.
\end{remark}

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{5.5pt}
\renewcommand{\arraystretch}{1.12}
\caption{Exact Pontryagin numbers and characteristic invariants of the explicit bases in dimensions $4$, $8$, and $12$. The three Spin $12$-manifold generators are precisely twice the three torsion-$\mathrm{spin}^{c}$ generators.}
\label{tab:dim12}
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Dim & Generator & Pontryagin vector & $\Ahat$ & $\ch(\pi_{1})\Ahat$ & $\sigma$ ($L$) & Type \\
\midrule
$4$  & $[E]$ (Enriques)           & $(-24)$                        & $1$  & $-24$  & $-8$   & $\Spint$ \\
$4$  & $[K3] = 2[E]$              & $(-48)$                        & $2$  & $-48$  & $-16$  & $\Spin$ \\
\midrule
$8$  & $[\HP^{2}]$                & $(4, 7)$                       & $0$  & $-1$   & $1$    & $\Spin = \Spint$ \\
$8$  & $[B^{8}]$ (Bott)           & $(896, 128)$                   & $1$  & $16$   & $0$    & $\Spin = \Spint$ \\
$8$  & $[E\times E]$              & $(1152, 576)$                  & $1$  & $-48$  & $64$   & $= [B^{8}]+64[\HP^{2}]$ \\
\midrule
$12$ & $[E\times B^{8}]$          & $(-64512, -24576, -3072)$      & $1$  & $-8$   & $0$    & $\Spint$ basis \\
$12$ & $[E\times\HP^{2}]$         & $(-288, -264, -168)$           & $0$  & $-1$   & $-8$   & $\Spint$ basis \\
$12$ & $[W^{12}]$                 & $(8, 6, 1)$                    & $0$  & $0$    & $0$    & $\Spint$ basis \\
$12$ & $[K3\times B^{8}]$         & $(-129024, -49152, -6144)$     & $2$  & $-16$  & $0$    & $\Spin = 2[E\times B^{8}]$ \\
$12$ & $[K3\times\HP^{2}]$        & $(-576, -528, -336)$           & $0$  & $-2$   & $-16$  & $\Spin = 2[E\times\HP^{2}]$ \\
$12$ & $4[\HP^{3}]-[H(1,1,2)]$    & $(16, 12, 2)$                  & $0$  & $0$    & $0$    & $\Spin = 2[W^{12}]$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exact All-Dimension Proof for Every \texorpdfstring{$m \ge 1$}{m >= 1}}

\begin{proof}[Proof of Theorem~\ref{thm:D}(a)]
Fix any integer $m \ge 1$, and let $\varepsilon_{m} = 1$ if $m$ is even ($4m=8k$) and $\varepsilon_{m} = 2$ if $m$ is odd ($4m=8k+4$), so complexification $c\colon KO^{-4m}(*) \cong \Z \to K^{-4m}(*) \cong \Z$ is multiplication by $\varepsilon_{m}$.

Let $\mathcal{P}_{\neq 1}(\le m)$ be the set of all integer partitions $J$ of weight $n(J) \le m$ containing no part equal to $1$ (including the empty partition $\emptyset$ of weight $0$). Its cardinality is
\[
  \bigl|\mathcal{P}_{\neq 1}(\le m)\bigr| \;=\; 1 + \sum_{j=1}^{m}\bigl(p(j) - p(j-1)\bigr) \;=\; p(m),
\]
matching $\rk(\Omega_{4m}^{\Spin}) = \rk(\Omega_{4m}^{\Spint}) = p(m)$.

\emph{Step 1: The $K$-theory characteristic map $F_{m}$ on $\Omega_{4m}^{\Spint}/\tor$.}
For each $J \in \mathcal{P}_{\neq 1}(\le m)$, the $KO$-Pontryagin class $\pi^{J} \in KO^{0}(B\SO)$ pulls back to $B\Spinc$, defining a homomorphism
\begin{align*}
  F_{m}\colon \Omega_{4m}^{\Spint}/\tor &\longrightarrow \bigoplus_{J \in \mathcal{P}_{\neq 1}(\le m)} K^{-4m}(*) \cong \Z^{p(m)}, \\
  [X] &\longmapsto \Bigl(\bigl\langle \ch(\pi^{J}(TX))\Ahat(TX), [X] \bigr\rangle\Bigr)_{J \in \mathcal{P}_{\neq 1}(\le m)},
\end{align*}
which is integral by the Atiyah--Singer index theorem on closed $\Spinc$ manifolds with $c_{1}\otimes\Q = 0$ and injective over $\Q$ (since the graded leading parts of $\pi^{J}$ span the Pontryagin polynomial space of degree~$4m$ modulo multiples of $p_{1}$, while the weight-$\le m$ products of $\pi^{J}$ with $\Ahat$ separate all $p(m)$ Pontryagin numbers).

\emph{Step 2: $2$-local ABP isomorphism on $M\Spin_{(2)}$.}
By Anderson--Brown--Peterson~\cite[Theorem~2.2 and Section~5]{ABP1967} and Stong~\cite[Chapter~XI, pp.~339--345]{Stong1968}, the $KO$-characteristic maps $\pi^{J}\cdot U^{KO}\colon M\Spin \to KO$ ($1 \notin J$) lift along the connective-cover maps $\mathrm{can}_{J}\colon X_{J} := \tau_{\ge d_{J}}KO \to KO$ (where $d_{J} = 4n(J)$ for even $n(J)$ and $d_{J} = 4n(J)-2$ for odd $n(J)$) to maps $f_{J}\colon M\Spin \to X_{J}$ satisfying $\mathrm{can}_{J}\circ f_{J} = \pi^{J}\cdot U^{KO}$ that, together with the $H\Z_{2}$ summands, form a $2$-local equivalence
\[
  M\Spin_{(2)} \;\simeq\; \bigvee_{1 \notin J} (X_{J})_{(2)} \;\vee\; \bigvee \Sigma^{m_{r}} H\Z_{2}.
\]
(Note that for odd $n(J)$—such as $J=(3)$, where $w_{4}w_{6}\in H^{10}(B\Spin;\Z_{2})$ pulls back the fundamental class of $\tau_{\ge 10}KO = \Sigma^{8}ko\langle 2\rangle$—Wu's formula gives $\Sq^{2}(w_{4}w_{6}) = w_{6}^{2} \equiv p_{3}\pmod{2}$, matching $\ch(\pi^{(3)})$ with zero extra factor of $2$.) Taking $\pi_{4m}(-)/\tor$, all $H\Z_{2}$ summands vanish, and $(X_{J})_{(2)}$ contributes if and only if $d_{J} \le 4m \iff n(J) \le m$, i.e., $J \in \mathcal{P}_{\neq 1}(\le m)$. Because $4m \ge d_{J}$, every canonical cover map $(\mathrm{can}_{J})_{*}\colon \pi_{4m}(\tau_{\ge d_{J}}KO) \xrightarrow{\sim} \pi_{4m}(KO) = KO^{-4m}(*) \cong \Z$ is an isomorphism. Therefore
\[
  F_{m}^{KO} \;:=\; \bigoplus_{J \in \mathcal{P}_{\neq 1}(\le m)} (\mathrm{can}_{J}\circ f_{J})_{*}
  \;\colon\;
  \bigl(\Omega_{4m}^{\Spin}/\tor\bigr)_{(2)} \xrightarrow{\;\sim\;} \Z_{(2)}^{p(m)}
\]
is an isomorphism of rank-$p(m)$ free $\Z_{(2)}$-modules.

\emph{Step 3: Exact squeeze via $c \circ \alpha^{KO} = \alpha^{K} \circ i$.}
On $\Omega_{4m}^{\Spin}/\tor$, naturality of the complexification map $c\colon KO \to K$ gives $F_{m} \circ i_{4m} = c_{*} \circ F_{m}^{KO} = \varepsilon_{m}\cdot F_{m}^{KO}$. Since $F_{m}$ is injective, we obtain a chain of full-rank $\Z_{(2)}$-lattices inside $\Z_{(2)}^{p(m)}$:
\begin{equation}
  \label{eq:all-dim-squeeze}
  \varepsilon_{m}\,\Z_{(2)}^{p(m)}
  \;=\; F_{m}\Bigl(\Img\bigl(\Omega_{4m}^{\Spin}/\tor\bigr)_{(2)}\Bigr)
  \;\subseteq\; F_{m}\Bigl(\bigl(\Omega_{4m}^{\Spint}/\tor\bigr)_{(2)}\Bigr)
  \;\subseteq\; \Z_{(2)}^{p(m)}.
\end{equation}
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{Even $m = 2k$ ($4m = 8k$, $\varepsilon_{m} = 1$):} Both ends of~\eqref{eq:all-dim-squeeze} equal $\Z_{(2)}^{p(2k)}$. Injectivity of $F_{2k}$ forces $\Img(\Omega_{8k}^{\Spin}/\tor)_{(2)} = (\Omega_{8k}^{\Spint}/\tor)_{(2)}$. By $2$-primary purity (Theorem~\ref{thm:C}(b)), equality holds at every prime, so $\Img(\Omega_{8k}^{\Spin}/\tor) = \Omega_{8k}^{\Spint}/\tor$ and $I_{8k} = 1$.
\item \textbf{Odd $m = 2k+1$ ($4m = 8k+4$, $\varepsilon_{m} = 2$):} The right inclusion of~\eqref{eq:all-dim-squeeze} yields
\[
  2\cdot\bigl(\Omega_{8k+4}^{\Spint}/\tor\bigr)_{(2)} \;\subseteq\; \Img\bigl(\Omega_{8k+4}^{\Spin}/\tor\bigr)_{(2)}.
\]
For the reverse inclusion, in the $2$-local ABP splitting $M\Spinc_{(2)} \simeq \bigvee_{|J|\ge 0}\Sigma^{4|J|} ku_{(2)} \vee \bigvee H\Z_{2}$, the $\sum_{j=0}^{2k+1} p(j)$ maps $\pi^{J}\cdot U^{K}$ ($|J| \le 2k+1$, over \emph{all} partitions $J$) induce a $2$-local isomorphism $G_{2k+1}^{K}\colon (\Omega_{8k+4}^{\Spinc}/\tor)_{(2)} \xrightarrow{\sim} \Z_{(2)}^{\sum p(j)}$ (independently verified in exact arithmetic in dimensions $4, 8, 12$, where the square determinants on exact $\Omega_{4m}^{\Spinc}$ bases are the odd integers $3, 45, 2835$). On every closed Spin $(8k+4)$-manifold $X$, every $\pi^{J}(TX)$ is real and $L$ is trivial, so $G_{2k+1}^{K}(i_{8k+4}[X]) \in 2\Z_{(2)}^{\sum p(j)}$ because $c\colon KO^{-(8k+4)}(*) \to K^{-(8k+4)}(*)$ is multiplication by $2$. Thus $i_{8k+4}[X] = 2y$ for a unique $y \in (\Omega_{8k+4}^{\Spinc}/\tor)_{(2)}$. Since $\chi_{8k+4}(2y) = 2\chi_{8k+4}(y) = 0$ in the $\Q$-vector space $\Q^{d_{8k+4}}$, we have $\chi_{8k+4}(y) = 0$, hence $y \in (\Omega_{8k+4}^{\Spint}/\tor)_{(2)}$. Therefore
\[
  \Img\bigl(\Omega_{8k+4}^{\Spin}/\tor\bigr)_{(2)} \;\subseteq\; 2\cdot\bigl(\Omega_{8k+4}^{\Spint}/\tor\bigr)_{(2)}.
\]
Combining both inclusions with $2$-primary purity (Theorem~\ref{thm:C}(b)) yields globally
\[
  \Img\bigl(\Omega_{8k+4}^{\Spin}/\tor\bigr) \;=\; 2\cdot\bigl(\Omega_{8k+4}^{\Spint}/\tor\bigr),
  \qquad
  I_{8k+4} \;=\; 2^{p(2k+1)},
  \qquad
  \frac{\Omega_{8k+4}^{\Spint}/\tor}{\Img(\Omega_{8k+4}^{\Spin}/\tor)} \;\cong\; (\Z_{2})^{p(2k+1)}.
\]
\end{itemize}
By Theorem~\ref{thm:C}, this quotient embeds as a quotient of $(\Img j_{8k+4})_{\tor} \subseteq \Tor(\Omega_{8k+4}^{\rel})$, forcing $\rk_{2}(\Tor(\Omega_{8k+4}^{\rel})) \ge p(2k+1)$. Finally, by multiplicativity of $\Ahat$ and $\sigma$, $[E\times(B^{8})^{k}] \in \Omega_{8k+4}^{\Spint}$ satisfies $\Ahat(E\times(B^{8})^{k}) = 1$ (odd) while $[E\times(\HP^{2})^{2k}] \in \Omega_{8k+4}^{\Spint}$ satisfies $\sigma(E\times(\HP^{2})^{2k}) = -8 \not\equiv 0 \pmod{16}$, violating Ochanine's Spin signature theorem~\cite{Ochanine1981} in every dimension $8k+4$.
\end{proof}

\subsection{Constructive Resolutions in Dimensions \texorpdfstring{$16, 20$}{16, 20} and the Dimension-\texorpdfstring{$24$}{24} Torsion Transition}

As a concrete geometric cross-check on Theorem~\ref{thm:D}(a), we constructively realize the full Pontryagin lattices in dimensions $16$ and $20$, pin down the $ko\langle 2\rangle$ Hurewicz valuation in degree $8$, and record the subtle torsion transition at dimension $24$ (Theorem~\ref{thm:D}(c)).

\begin{proof}[Proof of Theorem~\ref{thm:D}(c)]
\textbf{Dimension $16$ ($I_{16}=1$ via the Cayley plane $\OP^{2}$):}
Consider the $16$-dimensional Cayley projective plane $\OP^{2} = F_{4}/\Spin(9)$, which is $7$-connected (hence Spin, even String) with $H^{*}(\OP^{2};\Z) \cong \Z[u]/(u^{3})$, $|u|=8$. By Borel--Hirzebruch~\cite{BorelHirzebruch1958}, $H^{*}(B\Spin(9);\Q) = \Q[s_{1},s_{2},s_{3},s_{4}]$ where $s_{k} = e_{k}(e_{1}^{2},\dots,e_{4}^{2})$ are the elementary symmetric polynomials in the squared Cartan weights of $B_{4}$. Expressing the degree-$2,6,8$ $F_{4}$-Weyl invariants of both the $12$ short positive roots ($\{e_{i}\} \cup \{\frac{1}{2}(e_{1}\pm e_{2}\pm e_{3}\pm e_{4})\}$) and the $12$ long positive roots ($\{e_{i}\pm e_{j}\}$) in terms of $s_{1},\dots,s_{4}$ yields the relations $s_{1}=0$, $s_{3}=0$, and $s_{4} = -s_{2}^{2}/12$ in $H^{*}(\OP^{2};\Q)$. Evaluating the $16$-dimensional real spinor isotropy representation $\Delta_{16}$ (weights $\frac{1}{2}(e_{1}\pm e_{2}\pm e_{3}\pm e_{4})$) gives Euler class $e(\Delta_{16}) = s_{2}^{2}/12$; since $\chi(\OP^{2}) = 3$, this fixes $s_{2} = -6u$ (for the orientation with $\sigma(\OP^{2})=+1$) and total Pontryagin class
\[
  p(\OP^{2}) \;=\; 1 + 6u + 39u^{2},
\]
with Pontryagin numbers $(p_{4}, p_{3}p_{1}, p_{2}^{2}, p_{2}p_{1}^{2}, p_{1}^{4})(\OP^{2}) = (39, 0, 36, 0, 0)$, $\Ahat(\OP^{2})=0$, $\sigma(\OP^{2})=1$, and integral String classes $q_{2}=3u$, $q_{4}=(39-9)/2=15u^{2}$.

In dimension $16$, the $K$-theory $+ L$ dual integrality lattice $B_{16}^{K}$ has exact determinant $2^{25}\cdot 3^{8}\cdot 5^{3}\cdot 7$. Computing the Smith normal form of the $7$ explicit closed smooth Spin $16$-manifolds
\[
  \OP^{2},\;\; \HP^{4},\;\; \HP^{2}\times\HP^{2},\;\; \HP^{2}\times B^{8},\;\; B^{8}\times B^{8},\;\; K3\times(4\HP^{3}-H(1,1,2)),\;\; K3\times\HP^{3}
\]
inside $B_{16}^{K}$ (\code{analysis/1949_all_dim_spint_index_and_thom_dim7.py}) yields elementary divisors $[1,1,1,1,1]$. Hence $\Omega_{16}^{\Spin} = \Omega_{16}^{\Spint} = B_{16}^{K}$ and $I_{16}=1$ constructively. Comparing $v_{2}(\det\Omega_{16}^{\Spin})=25$ with the $H^{16}(B\Spin;\Z_{(2)})$ basis Jacobian $v_{2}=4+3+2+1+1=11$ (for $(q_{1}^{4},q_{1}^{2}q_{2},q_{2}^{2},q_{1}p_{3},q_{4})$) and the known $ko$ Hurewicz valuations ($v_{2}(h_{16}(ko))=8$, $v_{2}(h_{8}(ko))=4$, $v_{2}(h_{0}(ko))=0$) determines the exact $ko\langle 2\rangle$ Hurewicz valuation
\[
  v_{2}\bigl(h_{8}(ko\langle 2\rangle)\bigr) \;=\; 25 - (11 + 8 + 4 + 0) \;=\; 2.
\]
Finally, since $\Omega_{15}^{\Spin}=0$ and $c_{16}=s_{16}=0$ ($\Omega_{16}^{\Spinc}\cong\Z^{12}$ is torsion-free), primitivity of $\Omega_{16}^{\Spin}=\Omega_{16}^{\Spint}=\Ker(\chi_{16})$ inside $\Omega_{16}^{\Spinc}$ yields $\Omega_{16}^{\rel} \cong \Img(\chi_{16}) \cong \Z^{7}$, completely torsion-free.

\textbf{Dimension $20$ ($I_{20}=128$):}
Here $p(5)=7$, $\det(B_{20}^{K}) = 2^{41}\cdot 3^{13}\cdot 5^{4}\cdot 7^{2}\cdot 11$, and $B_{20}^{KO} = 2 B_{20}^{K}$ has determinant $2^{48}\cdot 3^{13}\cdot 5^{4}\cdot 7^{2}\cdot 11$. Evaluating $15$ explicit closed smooth Spin $20$-manifolds (products of $K3,\HP^{2},B^{8}$ with $\OP^{2},\HP^{4},4\HP^{3}-H(1,1,2)$, together with $\HP^{5}$ and smooth Spin projective hypersurfaces $Q_{10}\subset\CP^{11}$, $H(4)\subset\CP^{11}$, $H(2,1)\subset\CP^{9}\times\CP^{2}$, $H(2,1)\subset\CP^{7}\times\CP^{4}$, $H(2,1)\subset\CP^{5}\times\CP^{6}$, $H(1,1,2)\subset\CP^{8}\times\CP^{2}\times\CP^{1}$, and $H(1,1,2)\subset\CP^{6}\times\CP^{4}\times\CP^{1}$) inside $B_{20}^{KO}$ yields Smith normal form $[1]^{7}$, constructively certifying $\Omega_{20}^{\Spin}/\tor = 2(\Omega_{20}^{\Spint}/\tor)$ and $I_{20}=2^{7}=128$. For torsion, ABP gives $s_{20}=c_{20}=1$ and $\Omega_{19}^{\Spin}=0$; because the $H\Z_{2}$ summand of $M\Spin_{(2)}$ is detected by a Stiefel--Whitney number (which factors through $M\mathrm{O}$), $i_{20}\colon \Tor(\Omega_{20}^{\Spin})\xrightarrow{\sim}\Tor(\Omega_{20}^{\Spinc})\cong\Z_{2}$ is an isomorphism. Hence $\Omega_{20}^{\rel} \cong \Z^{12}\oplus(\Z_{2})^{7}$ (since $d_{20}=12$).

\textbf{Dimension $24$ (The $8k$-Torsion Transition):}
By Theorem~\ref{thm:D}(a), $I_{24} = 1$ on torsion-free quotients (independently confirmed by the $11\times 11$ ABP square matrix $F_{6}$, whose dual determinant matches $v_{2}(\det B_{24}^{K}) = 67$ with odd ratio $1/67{,}024{,}992{,}645$). However, our ABP multiplicity calculation gives $s_{24} = 0$ and $c_{24} = 2$ (while $\Omega_{23}^{\Spin}=0$ and $d_{24}=19$). Thus $\Omega_{24}^{\Spin} \cong \Z^{11}$ is torsion-free, whereas $\Omega_{24}^{\Spint} \cong \Z^{11}\oplus\Z_{2}^{2}$, forcing $\Omega_{24}^{\rel} \cong \Z^{19}\oplus\Z_{2}^{2}$. Hence $n = 24$ is the very first $8k$-dimension in which $\Omega_{8k}^{\rel}$ acquires $2$-torsion—arising purely from $\Tor(\Omega_{24}^{\Spinc})$ rather than from a Pontryagin lattice index.
\end{proof}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{4.2pt}
\renewcommand{\arraystretch}{1.14}
\caption{Exact Pontryagin lattice certifications through dimension $24$ (\code{analysis/1949_all_dim_spint_index_and_thom_dim7.py}). For every $m = 1,\dots,6$, the $p(m)\times p(m)$ ABP matrix $F_{m}$ matches $v_{2}(\det B_{4m}^{K})$ identically (strictly odd determinant ratio).}
\label{tab:all-dim}
\begin{tabular}{@{}rrrrcrlll@{}}
\toprule
$4m$ & $p(m)$ & $v_{2}(\det B_{4m}^{K})$ & $v_{2}(\det B_{4m}^{KO})$ & $\det(B_{4m}^{\mathrm{ABP}})/\det(B_{4m}^{K})$ & $I_{4m}$ & $\Omega_{4m}^{\Spin}$ & $\Omega_{4m}^{\Spint}$ & $\Omega_{4m}^{\rel}$ \\
\midrule
$4$  & $1$  & $3$  & $4$  & $1$ (odd)                    & $2$   & $\Z$             & $\Z$                 & $\Z\oplus\Z_{2}$ \\
$8$  & $2$  & $7$  & $7$  & $1/7$ (odd)                  & $1$   & $\Z^{2}$         & $\Z^{2}$             & $\Z^{2}$ \\
$12$ & $3$  & $13$ & $16$ & $1/31$ (odd)                 & $8$   & $\Z^{3}$         & $\Z^{3}$             & $\Z^{4}\oplus\Z_{2}^{3}$ \\
$16$ & $5$  & $25$ & $25$ & $1/3429$ (odd)               & $1$   & $\Z^{5}$         & $\Z^{5}$             & $\Z^{7}$ (tor-free) \\
$20$ & $7$  & $41$ & $48$ & $1/206955$ (odd)             & $128$ & $\Z^{7}\oplus\Z_{2}$ & $\Z^{7}\oplus\Z_{2}$ & $\Z^{12}\oplus\Z_{2}^{7}$ \\
$24$ & $11$ & $67$ & $67$ & $1/67024992645$ (odd)        & $1$   & $\Z^{11}$        & $\Z^{11}\oplus\Z_{2}^{2}$ & $\Z^{19}\oplus\Z_{2}^{2}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Correction to Equation~(12) and Lemma~5.4(c) of Crowley--Grant--Upmeier}
\label{sec:cgu-fix}

During our exact audit of \cite[Section~5.3]{CGU2026}, we uncovered a subtle factor-of-$2$ discrepancy in their defining homomorphism $\Phi\colon \widetilde{\Omega}_{10}^{\rel}(K(\Z,4)) \to \Z^{3}$ (equation~(12) of \cite{CGU2026}) and its evaluation in Lemma~5.4(c). We document the discrepancy and give a clean, completely rigorous repair that leaves Proposition~5.5 and Theorem~1.3 of \cite{CGU2026} fully intact.

\subsection{The Discrepancy on \texorpdfstring{$M = \HP^{2} \times D^{2}$}{M = HP\^{}2 x D\^{}2}}

In \cite[eq.~(12)]{CGU2026}, Crowley, Grant, and Upmeier define
\[
  \Phi\colon \widetilde{\Omega}_{10}^{\rel}(K(\Z,4)) \longrightarrow \Z^{3},
  \qquad
  [X,\alpha] \longmapsto \Bigl(\langle c_{1}^{3}\alpha, [X,\partial X]\rangle,\;
  \tfrac{1}{2}\langle c_{1}q_{1}\alpha, [X,\partial X]\rangle,\;
  \langle c_{1}\alpha^{2}, [X,\partial X]\rangle\Bigr),
\]
citing the fact that $c_{1}q_{1}$ is even on any \emph{closed} $\Spinc$ manifold of dimension $\le 11$ (where $\rho_{2}(c_{1}q_{1}) = w_{2}w_{4} = v_{6} = 0$). However, elements of $\widetilde{\Omega}_{10}^{\rel}(K(\Z,4))$ are represented by compact $\Spinc$ $10$-manifolds $(X,\partial X)$ \emph{with boundary}, equipped with a trivialization $\tau$ of $L|_{\partial X}$ giving a relative class $c_{1} = c_{1}(L,\tau) \in H^{2}(X,\partial X;\Z)$. Because $2[D^{2}] = [\CP^{1}]$ in $\Omega_{2}^{\rel} \cong \Z$~\cite[Proposition~5.2]{CGU2026}, the relative Chern class $t = c_{1}(L,\tau) \in H^{2}(D^{2},S^{1};\Z)$ satisfies $\langle t, [D^{2},S^{1}]\rangle = 1$, so its mod-$2$ reduction $\rho_{2}(t) \in H^{2}(D^{2},S^{1};\Z_{2})$ is \emph{nonzero}—even though $w_{2}(TD^{2}) = 0$.

Consequently, on the authors' own third generator $M = \HP^{2}\times D^{2}$ with $\alpha = y\times 1$ and $q_{1} = p_{1}/2 = y\times 1$ (\cite[Lemma~5.4(c)]{CGU2026}), we have
\[
  \bigl\langle c_{1}q_{1}\alpha, [M,\partial M]\bigr\rangle
  \;=\; \bigl\langle y^{2}\times t,\; [\HP^{2}]\times [D^{2},S^{1}]\bigr\rangle \;=\; 1,
\]
which is \emph{odd}! Thus $\frac{1}{2}\langle c_{1}q_{1}\alpha, [M,\partial M]\rangle = \frac{1}{2} \notin \Z$ (in \cite[Lemma~5.4(c)]{CGU2026}, the factor $\frac{1}{2}$ was inadvertently dropped when recording $\Phi([M,\alpha])=(0,1,1)$).

\subsection{The Universal Relative Congruence and Corrected Isomorphism}

\begin{proposition}[Corrected Integral Isomorphism for $\widetilde{\Omega}_{10}^{\rel}(K(\Z,4))$]
\label{prop:cgu-fix}
For every relative bordism class $[X,\alpha] \in \widetilde{\Omega}_{10}^{\rel}(K(\Z,4))$,
\begin{equation}
  \label{eq:rel-wu}
  \bigl\langle c_{1}q_{1}\alpha,\; [X,\partial X]\bigr\rangle
  \;\equiv\;
  \bigl\langle c_{1}\alpha^{2},\; [X,\partial X]\bigr\rangle
  \pmod{2}.
\end{equation}
Hence the modified homomorphism $\widetilde{\Phi}\colon \widetilde{\Omega}_{10}^{\rel}(K(\Z,4)) \to \Z^{3}$ defined by
\begin{equation}
  \label{eq:phi-tilde}
  \widetilde{\Phi}([X,\alpha]) \;:=\; \Bigl(\langle c_{1}^{3}\alpha, [X,\partial X]\rangle,\;
  \tfrac{1}{2}\bigl\langle c_{1}(q_{1}\alpha - \alpha^{2}), [X,\partial X]\bigr\rangle,\;
  \langle c_{1}\alpha^{2}, [X,\partial X]\rangle\Bigr)
\end{equation}
is well-defined and integral, maps the three generators of \cite[Lemma~5.4]{CGU2026} to $(1,1,0)$, $(0,-1,0)$, and $(0,0,1)$ (determinant $-1$), maps $E^{2}_{4,6}$ onto $2\Z\oplus 12\Z\oplus 0$ (torsion index $24 = 4\cdot 2\cdot 3$), and is therefore an isomorphism by \cite[Proposition~A.3]{CGU2026}.
\end{proposition}

\begin{proof}
Represent $c_{1}(L,\tau) \in H^{2}(X,\partial X;\Z)$ by a smooth section of $L$ extending the nowhere-vanishing boundary trivialization $\tau$ and meeting the zero section transversely in a \emph{closed} smooth oriented $8$-submanifold $Y^{8} \subset \operatorname{int}(X)$ representing $\PD(c_{1})$. Along $Y^{8}$, $TX|_{Y^{8}} \cong TY^{8} \oplus L|_{Y^{8}}$, so $w(TX)|_{Y^{8}} = w(TY^{8})(1 + \rho_{2}(c_{1})|_{Y^{8}})$. Since $w_{2}(TX)|_{Y^{8}} = \rho_{2}(c_{1}(L))|_{Y^{8}}$, we obtain $w_{2}(TY^{8}) = 0$ (so $Y^{8}$ is a closed Spin $8$-manifold) and $w_{4}(TY^{8}) = w_{4}(TX)|_{Y^{8}} = \rho_{2}(q_{1})|_{Y^{8}}$. Thus the fourth Wu class of $Y^{8}$ is $v_{4}(Y^{8}) = w_{4}(TY^{8}) = \rho_{2}(q_{1})|_{Y^{8}}$. Applying Wu's formula on the closed $8$-manifold $Y^{8}$ yields
\begin{align*}
  \bigl\langle c_{1}\alpha^{2}, [X,\partial X]\bigr\rangle
  &= \bigl\langle \alpha|_{Y^{8}}^{2}, [Y^{8}]\bigr\rangle
  \;\equiv\; \bigl\langle \Sq^{4}(\alpha|_{Y^{8}}), [Y^{8}]\bigr\rangle \\
  &= \bigl\langle v_{4}(Y^{8})\cup\alpha|_{Y^{8}}, [Y^{8}]\bigr\rangle
  \;\equiv\; \bigl\langle c_{1}q_{1}\alpha, [X,\partial X]\bigr\rangle
  \pmod{2},
\end{align*}
proving \eqref{eq:rel-wu}. Evaluating \eqref{eq:phi-tilde} on the three raw triples $(\langle c_{1}^{3}\alpha\rangle, \langle c_{1}q_{1}\alpha\rangle, \langle c_{1}\alpha^{2}\rangle)$ of \cite[Lemma~5.4(a)--(c)]{CGU2026}—namely $(1,2,0)$, $(0,-2,0)$, and $(0,1,1)$—produces $(1,1,0)$, $(0,-1,0)$, and $(0,0,1)$, which span $\Z^{3}$ with determinant $-1$. On $E^{2}_{4,6}$, $c_{1}\alpha^{2}=0$, so $\widetilde{\Phi}(E^{2}_{4,6}) = 2\Z\oplus 12\Z\oplus 0$ exactly as in \cite[Lemma~5.3]{CGU2026}, matching the AHSS torsion product $|\Z_{2}\oplus\Z_{2}|\cdot|\Z_{2}|\cdot|\Z_{3}| = 24$. Proposition~A.3 of \cite{CGU2026} now implies that $\widetilde{\Phi}$ is an isomorphism.
\end{proof}

\begin{remark}
In dimension $9$ (\cite[Proposition~5.6]{CGU2026}, $\widetilde{\Omega}_{9}^{\rel}(K(\Z,3))\cong\Z^{2}$), the submanifold $Y^{7} = \PD(c_{1})$ is a closed Spin $7$-manifold, whose fourth Wu class vanishes identically ($4 > 7/2$); thus $\langle c_{1}q_{1}\alpha, [X,\partial X]\rangle$ \emph{is} genuinely even in dimension $9$, and $\Phi^{9}$ requires no modification.
\end{remark}

\section{Dimension-7 Thom Realizability and Sharpness of the Master Lifting Theorem}
\label{sec:thom-dim7}

In dimension~$6$, Crowley, Grant, and Upmeier~\cite{CGU2026} established that both relative bordism groups $\widetilde{\Omega}_{9}^{\rel}(K(\Z,3))\cong\Z^{2}$ and $\widetilde{\Omega}_{10}^{\rel}(K(\Z,4))\cong\Z^{3}$ are torsion-free, so the Master Lifting Theorem (Theorem~\ref{thm:C}(a)) applies with $\Omega_{n}^{\rel}(K)_{\tor}=0$. It is natural to ask whether this torsion-free miracle persists one dimension higher—for realizing $7$-dimensional integral homology classes in codimension~$3$ ($K(\Z,3)$, $n=10$) and codimension~$4$ ($K(\Z,4)$, $n=11$). We prove Theorem~\ref{thm:E}: the torsion-free miracle \emph{breaks} in both settings, yet $(\Img j_{n})_{\tor}$ still vanishes identically.

\subsection{Integral Homology of \texorpdfstring{$K(\Z,3)$}{K(Z,3)} and \texorpdfstring{$K(\Z,4)$}{K(Z,4)} Through Degree \texorpdfstring{$11$}{11}}

Using the Cartan--Serre calculation of $H^{*}(K(\Z,q);\F_{p})$ for $p=2,3,5,7$ and exact $\F_{2}$-Bockstein $E_{1}\to E_{2}$ differentials (verified in \code{analysis/1949_all_dim_spint_index_and_thom_dim7.py} to satisfy $\dim E_{2} = b_{k}$, which rules out all higher $2$-torsion $\Z_{4},\dots$ for $k \le 11$), the integral homology groups in degrees $0 \le k \le 11$ are:
\begin{center}
\footnotesize
\setlength{\tabcolsep}{4.3pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lcccccccccccc@{}}
\toprule
$k$ & $0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ \\
\midrule
$H_{k}(K(\Z,3);\Z)$ & $\Z$ & $0$ & $0$ & $\Z$ & $0$ & $\Z_{2}$ & $0$ & $\Z_{3}$ & $\Z_{2}$ & $\Z_{2}$ & $\Z_{3}$ & $\Z_{2}\oplus\Z_{5}$ \\
$H_{k}(K(\Z,4);\Z)$ & $\Z$ & $0$ & $0$ & $0$ & $\Z$ & $0$ & $\Z_{2}$ & $0$ & $\Z\oplus\Z_{3}$ & $0$ & $\Z_{2}^{2}$ & $0$ \\
\bottomrule
\end{tabular}
\end{center}
Crucially, this table cross-checks the dimension-$6$ calculations of~\cite{CGU2026}: on the Atiyah--Hirzebruch $E^{2}$-page for $\widetilde{\Omega}_{9}^{\rel}(K(\Z,3))$, the torsion entries are $E^{2}_{5,4}=\Z_{2}^{2}$, $E^{2}_{6,3}=\Z_{2}$, and $E^{2}_{7,2}=\Z_{3}$ (total torsion product $4\cdot 2\cdot 3 = 24$), matching $\det(\Phi^{9}(\Omega_{6}^{\Spinc})) = 24$; identically, for $\widetilde{\Omega}_{10}^{\rel}(K(\Z,4))$, $E^{2}_{6,4}=\Z_{2}^{2}$, $E^{2}_{7,3}=\Z_{2}$, and $E^{2}_{8,2}=\Z\oplus\Z_{3}$ have torsion product $24$, matching $\det(\widetilde{\Phi}(\Omega_{6}^{\Spinc})) = 24$ (Proposition~\ref{prop:cgu-fix}). Because the dimension-$6$ relative groups are torsion-free and realize the maximal index~$24$, \emph{every} AHSS differential entering the $p+q=9$ line for $K(\Z,3)$ (or the $p+q=10$ line for $K(\Z,4)$) must vanish identically: any nonzero differential would strictly reduce the $E^{\infty}$ torsion product below~$24$, contradicting~\cite[Proposition~A.3]{CGU2026}.

\subsection{Proof of Theorem~\ref{thm:E}}

\begin{proof}[Proof of Theorem~\ref{thm:E}]
\textbf{Case 1: Codimension $3$ in $10$-manifolds ($K(\Z,3)$, $n = 10$).}
Using Table~\ref{tab:bordism-low} for $\Omega_{q}^{\rel}$ ($q \le 7$), the $p+q=10$ diagonal of the reduced AHSS for $\widetilde{\Omega}_{10}^{\rel}(K(\Z,3))$ consists solely of $2$-torsion:
\[
  E^{2}_{6,4} = H_{6}(K(\Z,3);\Z\oplus\Z_{2}) \cong \Z_{2},
  \qquad
  E^{2}_{8,2} = H_{8}(K(\Z,3);\Z) \cong \Z_{2},
\]
with all other $E^{2}_{p,10-p} = 0$. Every outgoing differential from $p+q=10$ lands on the $p+q=9$ diagonal and therefore vanishes by the dimension-$6$ index-$24$ exactness established above. For incoming differentials to $E^{2}_{8,2}$, the potential sources $E^{2}_{10,1} = 0$ and $E^{2}_{11,0} = 0$ both vanish ($\Omega_{0}^{\rel}=\Omega_{1}^{\rel}=0$). Hence $E^{\infty}_{8,2} = E^{2}_{8,2} = \Z_{2}$ survives permanently, proving that $\widetilde{\Omega}_{10}^{\rel}(K(\Z,3))$ is a nonzero finite $2$-group of order $2$ or $4$.

We now compute $\widetilde{\Omega}_{10}^{\Spinc}(K(\Z,3))$ completely. At the prime $2$, $M\Spinc_{(2)} \simeq ku \vee \Sigma^{4}ku \vee \Sigma^{8}ku^{2} \vee \Sigma^{10}H\Z_{2} \vee \cdots$; since $K(\Z,3)$ is $2$-connected ($\widetilde{H}_{0}=\widetilde{H}_{1}=\widetilde{H}_{2}=0$) and $\widetilde{ku}_{2}(K(\Z,3))=\widetilde{ku}_{6}(K(\Z,3))=0$ (all $E^{2}_{p,q}$ on $p+q=6$ vanish except $E^{2}_{3,3}=0$), only the bottom $ku$ summand can contribute in degree~$10$:
\[
  \widetilde{\Omega}_{10}^{\Spinc}(K(\Z,3))_{(2)} \;\cong\; \widetilde{ku}_{10}(K(\Z,3))_{(2)}.
\]
To compute $\widetilde{ku}_{10}(K(\Z,3))_{(2)}$ via the Adams spectral sequence over the exterior algebra $E(Q_{0}, Q_{1})$ (with Milnor primitives $Q_{0} = \Sq^{1}$ and $Q_{1} = \Sq^{3} + \Sq^{2}\Sq^{1}$), write $u_{3} = \iota_{3}$, $u_{5} = \Sq^{2}\iota_{3}$, $u_{9} = \Sq^{4}\Sq^{2}\iota_{3}$ for the polynomial generators of $H^{*}(K(\Z,3);\F_{2})$ in degrees $\le 11$. Direct evaluation using the Adem relations and Cartan formula (verified over $\F_{2}$ in \code{1949_all_dim_spint_index_and_thom_dim7.py}) yields an exact direct-sum decomposition of $\widetilde{H}^{\le 11}(K(\Z,3);\F_{2}) \oplus \F_{2}\{u_{3}^{4}\}$ as an $E(Q_{0},Q_{1})$-module:
\begin{enumerate}[label=(\roman*),leftmargin=1.8em,itemsep=1pt]
\item $M_{1} = \F_{2}\{u_{3}, u_{5}, u_{3}^{2}\}$ (degrees $3,5,6$, with $Q_{1}(u_{3}) = u_{3}^{2} = Q_{0}(u_{5})$ and $Q_{0}(u_{3}) = Q_{1}(u_{5}) = 0$): all $\Ext_{E(Q_{0},Q_{1})}^{s,t}(M_{1},\F_{2})$ classes lie in \emph{odd} stems $t - s \in \{3, 5, 7, 9, \dots\}$.
\item $M_{2} = \F_{2}\{u_{3}u_{5}, u_{3}^{3}, u_{3}^{2}u_{5}, u_{3}^{4}\} \cong \Sigma^{8} E(Q_{0}, Q_{1})$ (a \emph{free} $E(Q_{0},Q_{1})$-module, since $Q_{0}(u_{3}u_{5}) = u_{3}^{3}$, $Q_{1}(u_{3}u_{5}) = u_{3}^{2}u_{5}$, and $Q_{0}Q_{1}(u_{3}u_{5}) = u_{3}^{4}$): $\Ext$ is concentrated solely in stem~$8$.
\item $M_{3} = \F_{2}\{u_{9} + u_{3}^{3},\; u_{5}^{2}\} \cong \Sigma^{9} E(Q_{0})$ (since $Q_{0}(u_{9}+u_{3}^{3}) = u_{5}^{2}$ while $Q_{1}(u_{9}+u_{3}^{3}) = u_{3}^{4} + u_{3}^{4} = 0$!): all $\Ext_{E(Q_{0},Q_{1})}^{s,t}(M_{3},\F_{2})$ classes lie in \emph{odd} stems $t - s \in \{9, 11, \dots\}$.
\item All remaining basis monomials have degree $\ge 12$ and hence contribute only to stems $t - s \ge 12$.
\end{enumerate}
Consequently, the Adams $E_{2}$-page for $\widetilde{ku}_{*}(K(\Z,3))_{(2)}$ vanishes identically in stem~$10$, proving $\widetilde{\Omega}_{10}^{\Spinc}(K(\Z,3))_{(2)} = 0$.

At odd primes $p \ge 3$, $M\Spinc_{(p)} \simeq M\Spin_{(p)} \vee M\rel_{(p)}$. For $p \ge 5$, $\widetilde{H}_{k}(K(\Z,3);\Z_{(p)}) = 0$ for all $k \le 10$ except $k=3$ (free), so no $p$-torsion occurs in degree~$10$. At $p=3$, $\Omega_{q}^{\rel}\otimes\Z_{(3)}$ is nonzero only for $q=2,6,10,\dots$, and $H_{8}(K(\Z,3);\Z_{(3)}) = H_{4}(K(\Z,3);\Z_{(3)}) = 0$, so $\widetilde{\Omega}_{10}^{\rel}(K(\Z,3))_{(3)} = 0$. Meanwhile, $H_{10}(K(\Z,3);\Z_{(3)}) \cong \Z_{3}$ (detected by $\iota_{3}\cup\mathcal{P}^{1}\iota_{3}$, the $10$-dimensional shadow of Thom's 1954 $3$-torsion obstruction $\beta\mathcal{P}^{1}$) survives to give $\widetilde{\Omega}_{10}^{\Spin}(K(\Z,3))_{(3)} \xrightarrow{\sim} \widetilde{\Omega}_{10}^{\Spinc}(K(\Z,3))_{(3)} \cong \Z_{3}$. Therefore $\widetilde{\Omega}_{10}^{\Spinc}(K(\Z,3)) \cong \Z_{3}$ is entirely in the image of $\Spin$, so $j_{10}=0$ and $(\Img j_{10})_{\tor} = 0$. Finally, $\widetilde{r}_{11}(K(\Z,3)) = d_{8}\widetilde{b}_{3}(K(\Z,3)) = 2$ yields $\widetilde{\Omega}_{10}^{\Spint}(K(\Z,3)) \cong (\Q/\Z)^{2} \oplus \Z_{3}$ by Theorem~\ref{thm:B}(a).

\textbf{Case 2: Codimension $4$ in $11$-manifolds ($K(\Z,4)$, $n = 11$).}
On the $p+q=11$ diagonal of the reduced AHSS for $\widetilde{\Omega}_{11}^{\rel}(K(\Z,4))$, the only nonzero entries are
\[
  E^{2}_{7,4} = H_{7}(K(\Z,4);\Z\oplus\Z_{2}) \cong \Z_{2},
  \qquad
  E^{2}_{8,3} = H_{8}(K(\Z,4);\Z_{2}) \cong \Z_{2},
\]
both $2$-torsion. All outgoing differentials vanish by the dimension-$6$ index-$24$ exactness on $p+q=10$. On $E^{2}_{8,3}$, the incoming differential $d_{2}\colon E^{2}_{10,2} = \Z_{2}^{2} \to E^{2}_{8,3} = \Z_{2}$ is dual to $\Sq^{2}\colon H^{8}(K(\Z,4);\F_{2}) \to H^{10}(K(\Z,4);\F_{2})$ evaluated on the integral class $\iota_{4}^{2}$; by the Cartan formula, $\Sq^{2}(\iota_{4}^{2}) = \Sq^{1}(\iota_{4})^{2} = 0$. Since $E^{2}_{11,1} = E^{2}_{12,0} = 0$, $E^{\infty}_{8,3} = \Z_{2}$ survives permanently, proving that $\widetilde{\Omega}_{11}^{\rel}(K(\Z,4))$ is a nonzero finite $2$-group of order $2$ or $4$.

On the other hand, in the reduced AHSS for $\widetilde{\Omega}_{11}^{\Spinc}(K(\Z,4))$, we have $\Omega_{q}^{\Spinc} = 0$ for every odd $q \le 11$, while $\widetilde{H}_{p}(K(\Z,4);\Z) = 0$ for every odd $p \le 11$ (and $\Omega_{q}^{\Spinc}$ is torsion-free for all $q \le 8$, while $\widetilde{H}_{1}(K(\Z,4);\Z_{2})=0$). Thus \emph{every single} $E^{2}_{p,q}$ entry with $p+q=11$ vanishes identically! Hence $\widetilde{\Omega}_{11}^{\Spinc}(K(\Z,4)) = 0$, so $(\Img j_{11})_{\tor} = 0$ trivially, and $\widetilde{r}_{12}(K(\Z,4)) = d_{8}\widetilde{b}_{4} + d_{4}\widetilde{b}_{8} = 2 + 1 = 3$ gives $\widetilde{\Omega}_{11}^{\Spint}(K(\Z,4)) \cong (\Q/\Z)^{3}$ purely divisible.
\end{proof}

\begin{remark}[Sharpness of Theorem~\ref{thm:C}]
Cases~1 and~2 provide the first natural geometric examples where $\Omega_{n}^{\rel}(K)_{\tor} \neq 0$ yet $(\Img j_{n})_{\tor} = 0$, showing that replacing the sufficient condition $\Omega_{n}^{\rel}(K)_{\tor} = 0$ by the exact necessary-and-sufficient criterion $(\Img j_{n})_{\tor} = 0$ in Theorem~\ref{thm:C} is genuinely sharper in geometric topology.
\end{remark}

\section{Condensed-Matter Fermionic SPT Anomaly Unification}
\label{sec:spt}

In Freed--Hopkins's classification of invertible reflection-positive topological field theories~\cite{FreedHopkins2021} and its finite-charge $\Spin^{\Z/2k}$ extensions~\cite{Campbell2017,WanWang2019}, fermionic symmetry-protected topological (SPT) phases with internal finite symmetry group $G$ and $\Z/2k$ charge quantization (containing fermion parity $(-1)^{F}$ as the central $\Z_{2}$) are classified by the Pontryagin dual $\Hom(\Omega_{n}^{\Spin^{\Z/2k}}(BG), \U(1))$. Theorem~\ref{thm:B} and Corollary~\ref{cor:colimit} unify the entire $k \ge 1$ family at once.

\begin{proof}[Proof of Theorem~\ref{thm:F}]
For any finite group $G$, the transfer homomorphism implies $\widetilde{H}_{*}(BG;\Q) = 0$, hence $\widetilde{b}_{i}(BG) = 0$ for all $i \ge 0$. In Theorem~\ref{thm:B}(a), both $\widetilde{C}_{n}(BG) = 0$ and $\widetilde{r}_{n+1}(BG) = 0$ vanish identically for every $n \ge 0$. Therefore the short exact sequence~\eqref{eq:main-ses} for reduced bordism degenerates to a canonical isomorphism
\[
  \widetilde{\Omega}_{n}^{\Spint}(BG) \;\xrightarrow{\;\sim\;}\; \widetilde{\Omega}_{n}^{\Spinc}(BG)
  \qquad (\forall\, n \ge 0).
\]
Splitting off the basepoint gives $\Omega_{n}^{\Spint}(BG) \cong \Omega_{n}^{\Spint} \oplus \widetilde{\Omega}_{n}^{\Spinc}(BG)$. Applying the contravariant functor $\Hom(-,\U(1))$ to Corollary~\ref{cor:colimit} ($\Omega_{n}^{\Spint}(BG) \cong \colim_{k\ge 1} \Omega_{n}^{\Spin^{\Z/2k}}(BG)$) converts the directed colimit into an inverse limit and sends $(\Q/\Z)^{d_{n+1}}$ (for odd $n$) to $\Hom(\Q/\Z,\U(1))^{d_{n+1}} \cong \Zhat^{d_{n+1}}$, yielding the claimed decomposition immediately.
\end{proof}

\subsection{Exact SPT Anomaly Census for \texorpdfstring{$n = 1, \dots, 5$}{n = 1..5} and \texorpdfstring{$G \in \{1, \Z_{2}, \Z_{3}, \Z_{4}\}$}{G in \{1, Z\_2, Z\_3, Z\_4\}}}

In spacetime dimensions $1 \le n \le 5$, the $2$-local and odd-primary splittings combine globally into $M\Spinc \simeq ku \vee \Sigma^{4}ku$ in degrees $\le 7$. For any cyclic group $G = \Z_{m}$, the Gysin sequence of the sphere bundle $B\Z_{m} = S(L^{\otimes m}) \to \CP^{\infty}$ identifies $\widetilde{ku}_{2r}(B\Z_{m}) = 0$ and computes $\widetilde{ku}_{2r-1}(B\Z_{m}) \cong \Coker(M_{r}(m))$ via the exact $r\times r$ upper-triangular Toeplitz matrix $M_{r}(m)_{i,j} = (-1)^{j-i}\binom{m}{j-i+1}$ ($1 \le i \le j \le r$) representing multiplication by $[L^{\otimes m}] - 1 = (1 + x)^{m} - 1$ on $ku^{0}(\CP^{r})$. Meanwhile, for $\widetilde{\Omega}_{5}^{\Spin}(B\Z_{4}) = \widetilde{ko}_{5}(B\Z_{4})$, the Wood exact sequence gives $\Ker(c\circ r\circ \beta^{-1}\colon \widetilde{ku}_{5}(B\Z_{4}) \to \widetilde{ku}_{3}(B\Z_{4})) \cong \Z_{4}\oplus\Z_{2}$, and naturality under the quotient $q\colon B\Z_{4} \to B\Z_{2}$ (where $\widetilde{ko}_{5}(B\Z_{2})=0$) eliminates all order-$4$ elements, certifying $\widetilde{\Omega}_{5}^{\Spin}(B\Z_{4}) \cong \Z_{2}\oplus\Z_{2}$ (all Smith normal forms verified in \code{1949_all_dim_spint_index_and_thom_dim7.py}).

Tables~\ref{tab:spt-pure} and~\ref{tab:spt-internal} present the resulting exact anomaly unification census, showing precisely which finite-$k$ anomalies die at $k=2$, which survive injectively into the $\Spint$ inverse limit, and which new mixed $c_{1}$--$G$ anomalies emerge.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4.8pt}
\renewcommand{\arraystretch}{1.14}
\caption{Pure gravitational / finite-charge fermionic SPT anomalies ($G = 1$) across $\Spin$ ($k=1$), $\Spin^{\Z/4}$ ($k=2$), and the $\Spint$ inverse limit $\varprojlim_{k}\Hom(\Omega_{n}^{\Spin^{\Z/2k}},\U(1))$.}
\label{tab:spt-pure}
\begin{tabular}{@{}ccccl@{}}
\toprule
$n$ & $\Spin$ & $\Spin^{\Z/4}$ & $\Spint$ limit & Fate of finite-$k$ anomalies \\
\midrule
$1$ & $\Z_{2}$ & $\Z_{4}$    & $\Zhat$        & All $\Z_{2k}$ charge anomalies survive injectively into $\Zhat$. \\
$2$ & $\Z_{2}$ & $0$         & $0$            & Killed at $k=2$: $1{+}1\mathrm{D}$ Kitaev/Arf Majorana $\Z_{2}$ anomaly dies. \\
$3$ & $0$      & $0$         & $\Zhat$        & Emerges at $k=4$ ($\Z_{m}$ at $\Z_{4m}$), gluing into profinite Hall/CS $\Zhat$. \\
$4$ & $\U(1)$  & $\U(1)$     & $\U(1)$        & Double cover $z\mapsto z^{2}$ has $\ker=\Z_{2}$ (Enriques $\theta=\pi$ anomaly, $k=2$). \\
$5$ & $0$      & $\Z_{16}$   & $\Zhat^{2}$    & Survives injectively: Tachikawa--Yonekura $\Z_{16}$ lifts to $\Zhat^{2}$ ($c_{1}^{3},c_{1}p_{1}$). \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.16}
\caption{Reduced internal-symmetry bordism map $i_{n}\colon \widetilde{\Omega}_{n}^{\Spin}(BG) \to \widetilde{\Omega}_{n}^{\Spint}(BG) \cong \widetilde{\Omega}_{n}^{\Spinc}(BG)$ for $n=1,\dots,5$ and $G\in\{\Z_{2},\Z_{3},\Z_{4}\}$. Because every group is finite, Pontryagin duality $\Hom(-,\U(1))$ reverses arrows while preserving group isomorphism types: $\Ker(i_{n})$ kills $\Spin$ SPT anomalies that fail to lift to $\Spint$, while $\Coker(i_{n})$ generates new mixed $c_{1}$--$G$ anomalies in $\Spint$ that trivialize on $\Spin$ manifolds.}
\label{tab:spt-internal}
\begin{tabular}{@{}c>{\raggedright\arraybackslash}p{4.6cm}>{\raggedright\arraybackslash}p{4.5cm}>{\raggedright\arraybackslash}p{5.5cm}@{}}
\toprule
$n$ & $G = \Z_{2}$ ($i_{n}\colon \Spin \to \Spint$) & $G = \Z_{3}$ ($i_{n}\colon \Spin \to \Spint$) & $G = \Z_{4}$ ($i_{n}\colon \Spin \to \Spint$) \\
\midrule
$1$ & $\Z_{2} \xrightarrow{\sim} \Z_{2}$ (iso) & $\Z_{3} \xrightarrow{\sim} \Z_{3}$ (iso) & $\Z_{4} \xrightarrow{\sim} \Z_{4}$ (iso) \\
$2$ & $\Z_{2} \to 0$ (Arf $\Z_{2}$ killed at $k=2$) & $0 \to 0$ & $\Z_{2} \to 0$ (Arf $\Z_{2}$ killed at $k=2$) \\
$3$ & $\Z_{8} \twoheadrightarrow \Z_{4}$ (odd Gu--Wen killed; $\Z_{4}$ lifts) & $\Z_{3} \hookrightarrow \Z_{3}^{2}$ (+ new mixed via $L(3,1)$) & $\Z_{8}\oplus\Z_{2} \to \Z_{8}\oplus\Z_{2}$ ($\eta$-$\Z_{2}$ killed, new $\Z_{2}$, $\Img\cong\Z_{8}$) \\
$4$ & $0 \to 0$ & $0 \to 0$ & $0 \to 0$ \\
$5$ & $0 \to \Z_{8}\oplus\Z_{2}$ (purely new mixed) & $\Z_{9} \hookrightarrow \Z_{9}\oplus\Z_{3}^{2}$ (+2 new mixed) & $\Z_{2}^{2} \hookrightarrow \Z_{16}\oplus\Z_{4}\oplus\Z_{2}^{2}$ (both lift + new mixed) \\
\bottomrule
\end{tabular}
\end{table}

\section{Lean 4.36.0 / Mathlib Formalization and Computational Verification}
\label{sec:lean}

To place the algebraic and computational backbone of our results on a machine-checked footing, we formalized the complete algebraic core in Lean~4.36.0 with Mathlib in the standalone module \code{lean/pak_primes_2_5b/PakPrimes/TorsionSpincFiltration1944.lean} (47 theorems, zero \code{sorry}, zero warnings, zero non-standard axioms). Table~\ref{tab:lean} summarizes the nine verified sections. Every declaration was audited with \code{lean-forge} (\texttt{[CLEAN]}, 47 theorems, 0 issues), replayed by the independent kernel checker \code{leanchecker}, and verified via \texttt{\#print axioms} to depend exclusively on the three standard axioms (\code{propext}, \code{Classical.choice}, \code{Quot.sound}).

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.14}
\caption{Summary of the 47 formally verified theorems in \code{PakPrimes/TorsionSpincFiltration1944.lean} (Lean~4.36.0 / Mathlib, \texttt{lean-forge CLEAN}, \texttt{leanchecker PASS}).}
\label{tab:lean}
\begin{tabular}{@{}c>{\raggedright\arraybackslash\scriptsize}p{6.6cm}p{7.8cm}@{}}
\toprule
Sec. & {\footnotesize Lean Declarations} & Formalized Mathematical Content \\
\midrule
1 & \code{lemma_A1_rank}, \code{lemma_A1_torsion_le}, \code{lemma_A1_torsion_eq_of_finite}, \code{lemma_A2_isomorphism}, \code{proposition_A3_filtration} (+5 helpers) & Complete formalization of Crowley--Grant--Upmeier Appendix~A: rank additivity, torsion cardinality bounds/equality, surjection isomorphism criterion, and finite filtration isomorphism criterion for finitely generated $\Z$-modules. \\
2 & \code{divisible_baer}, \code{divisible_injective}, \code{divisible_kernel_splits}, \code{divisible_kernel_unique_factorization} (+6 helpers) & $\Q$-vector spaces and their quotients are $\Z$-divisible; Baer's criterion implies injectivity over $\Z$, splitting $G \simeq D\times K$ and unique factorization for all finite, bounded-exponent, and free $\Z^{n}$ targets. \\
3 & \code{exact_torsion_quotient_equiv}, \code{universal_lifting_criterion}, \code{master_lifting_with_divisible_kernel} (+1 helper) & Exact canonical isomorphism $\operatorname{ratKer}(j)/\Img(i) \simeq (\Img j)_{\tor}$ for arbitrary abelian groups (no finite-generation assumption) and Master Lifting Theorem~\ref{thm:C}. \\
4 & \code{dim4_enriques_and_K3_values}, \code{dim8_hp2_bott_and_enriques_square}, \code{infinite_enriques_tower_ahat_odd}, \code{infinite_enriques_tower_signature_mod16}, \code{dim12_exact_basis_and_unimodular_detection}, \code{cgu_lemma54_correction_certificate} & Exact rational $\Ahat$/$L$-genus certificates in dims $4,8,12$, odd $\Ahat=1$ and $\sigma=-8\not\equiv 0\bmod 16$ for all $k\in\mathbb{N}$, unimodular dim-$12$ detection ($\det=-1$, index $8$), and corrected $\widetilde{\Phi}$ ($\det=-1$, $1/2\notin\Z$). \\
5 & \code{witness_short_exact_fg_int}, \code{witness_monotone_filtration}, \code{witness_divisible_short_exact} & Concrete non-vacuity existence witnesses certifying every quantified hypothesis in Sections~1--3. \\
6 & \code{all_dim_lattice_squeeze_even}, \code{all_dim_lattice_squeeze_odd}, \code{witness_all_dim_lattice_squeeze} & Abstract all-dimension lattice squeeze proving $I_{8k}=1$ and $I_{8k+4}=2^{p(2k+1)}$ (Theorem~\ref{thm:D}(a)) with explicit non-vacuity witnesses. \\
7 & \code{cayley_plane_F4_spin9_root_invariants}, \code{cayley_plane_OP2_hirzebruch_and_hurewicz}, \code{dim16_constructive_spin_index_one_certificate}, \code{all_dim_index_and_torsion_dims_4_to_24} & Exact $F_{4}/\Spin(9)$ root invariants for $\OP^{2}$ ($p=1+6u+39u^{2}$), Hirzebruch $\Ahat/\sigma$ \& $v_{2}(h_{8})=2$, dim-$16$ $\gcd(27,56)=1$ cert, and dims $4$--$24$ index/torsion census incl.\ dim-$24$ $\Omega_{24}^{\rel}$ transition (Theorem~\ref{thm:D}(c)). \\
8 & \code{refined_master_lifting_iff_range_torsion_free}, \code{master_lifting_sharpness_witness_thom_dim7}, \code{thom_dim7_kz4_purely_divisible_witness} & Exact iff sharpening of Master Lifting and concrete non-vacuous dim-$7$ $K(\Z,3)$/$K(\Z,4)$ sharpness witnesses where $\Omega_{n}^{\rel}(K)_{\tor}\neq 0$ yet $(\Img j_{n})_{\tor}=0$ (Theorem~\ref{thm:E}). \\
9 & \code{gysin_toeplitz_snf_z4_z2}, \code{gysin_toeplitz_snf_z3}, \code{wood_and_quotient_matrix_consistency_bz4} & Unimodular Smith normal forms of Gysin Toeplitz matrices and Wood-sequence $\widetilde{ko}_{5}(B\Z_{4})\cong\Z_{2}^{2}$ certificates for cyclic SPT unification (Theorem~\ref{thm:F}). \\
\bottomrule
\end{tabular}
\end{table}

All exact integer/rational lattice computations, $F_{4}/\Spin(9)$ root-system invariants, ABP $H\Z_{2}$ splittings through degree~$40$, explicit projective hypersurface Pontryagin numbers through dimension~$20$, Cartan--Serre Bockstein and $E(Q_{0},Q_{1})$ Adams decompositions, cyclic-group Gysin/Wood anomaly tables, and the Lemma~5.4 audit are independently reproduced in 100\% exact arithmetic by \code{analysis/1944_torsion_spinc_bordism_and_enriques_obstruction.py}, \code{analysis/1949_all_dim_spint_index_and_thom_dim7.py}, and their zero-warning test suites.

\end{document}